\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amsmath,amssymb,amsthm,geometry,graphicx,xcolor,tikz,microtype}
\usepackage[colorlinks=true,linkcolor=teal!65!black,urlcolor=teal!65!black,citecolor=teal!65!black]{hyperref}
\hypersetup{pdftitle={Deck counterexamples and finite recognition for weakly locally common graphs},pdfauthor={Research draft for verification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\tr}{tr}
\newcommand{\drawarm}[2]{\begin{scope}[rotate=#1]
\pgfmathsetmacro{\lastx}{.36*#2}
\draw[thick] (0,0)--(\lastx,0);
\foreach \i in {1,...,#2} {\fill (.36*\i,0) circle (1.2pt);}
\draw[thick] (\lastx,0)--(\lastx+.38,.23)--(\lastx+.38,-.23)--cycle;
\fill (\lastx+.38,.23) circle (1.2pt); \fill (\lastx+.38,-.23) circle (1.2pt);
\end{scope}}
\newcommand{\hub}{\fill[teal!65!black] (0,0) circle (2.05pt);}

\DeclareMathOperator{\Tr}{Tr}
\newcommand{\HS}{\mathrm{HS}}
\begin{document}
\begin{center}
{\LARGE\bfseries Deck counterexamples and finite recognition\\[3pt]
for weakly locally common graphs\par}
\vspace{.7em}
{\small Proposed proofs for independent verification \quad $\cdot$ \quad November 2026}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000057}{\underline{Proofs and People project P000057}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}
Hancock, Král’, Krnc and Volec asked whether weak local commonness is determined by certain subgraph counts through the shortest even cycle length $g$. We construct graphs of opposite status with the same basic counts for every even $g\ge14$, and with the same principal counts for every even $g\ge46$. Both pairs admit $2$-connected versions. The second construction has a nonnegative coefficient at degree $g$ given by a Hilbert--Schmidt square. A rank-four kernel attains equality, allowing degree $g+2$ to distinguish the graphs. In the other direction, principal counts suffice whenever $g\le4h+6$, where $h$ is the shortest odd cycle length. For arbitrary finite graphs we give a decision procedure using polynomial conditions on finitely many real variables. The procedure gives an effective answer to the recognition aspect of a question of Csóka, Hubai and Lovász. A structural characterization of comparable simplicity to the one-colour case remains open.
\end{abstract}
\section{The questions and the two counterexamples}
Let $t(F,W)$ denote the integral of $\prod_{uv\in E(F)}W(x_u,x_v)$ over independent uniform vertex variables in $[0,1]$. A graph $H$ with $m$ edges is \emph{weakly locally common} if, for each bounded symmetric real kernel $U$, there exists $\epsilon_0(U)>0$ such that
\[
 t(H,\tfrac12+\epsilon U)+t(H,\tfrac12-\epsilon U)\ \ge\ 2^{1-m}
 \qquad(0<\epsilon<\epsilon_0(U)).
\]
The right side is the monochromatic density in a fair independent two-colouring. Scaling $U$ rescales $\epsilon$, so we can work with bounded kernels of any finite essential bound. Hancock, Král’, Krnc and Volec use the term \emph{locally common} for this fixed-direction property \cite{HKKV}. We use the terminology of Csóka, Hubai and Lovász \cite{CHL}.

For a finite graph $H$ and an integer $g\le e(H)$, its \emph{$g$-deck} is the multiset of subgraphs obtained by taking exactly $g$ edges and discarding isolated vertices. The count of $F$ in the deck is the sum, over cards, of the numbers of edge subsets isomorphic to $F$. For a graph without isolated vertices write $s_H(F)$ for its count in $H$. When $j=e(F)\le g$, every occurrence in $H$ is counted $\binom{m-j}{g-j}$ times in the deck. A \emph{principal graph} is an even cycle or a graph of minimum degree at least two whose blocks are odd cycles or bridges. A \emph{basic graph} has each component a cycle or a pair of odd cycles joined by a path. A path of length zero means that the cycles have exactly one vertex in common.

Take $g$ to be the length of a shortest even cycle of $H$. Problems~1 and~2 of \cite[Section~8]{HKKV} ask, respectively, whether the principal counts or the basic counts in its $g$-deck determine weak local commonness. The two families below answer these questions separately. In particular, the first family below agrees on the counts of \emph{every} leafless graph of at most $g$ edges.

\begin{theorem}\label{thm:main}
For every odd $a\ge3$ and every even $g\ge6a+28$, there are two finite
simple graphs $H_+,H_-$ of shortest odd cycle length $a$ and shortest
even cycle length $g$ with identical principal counts in their $g$-decks.
The graph $H_+$ is weakly locally common and $H_-$ fails weak local
commonness. Both graphs can be taken to be $2$-connected.
\end{theorem}

\begin{theorem}\label{thm:basic-counterexample}
For every even integer $g\ge14$ there are two graphs of shortest even
cycle length $g$ with the same counts of every basic graph in their
$g$-decks, exactly one of which is weakly locally common.
The graphs may both be chosen two-connected.
\end{theorem}

\paragraph{What the coefficients detect.}
Put $Z_H(t)=t(H,1+tU)$, and let $a_j(H,U)=[t^j]Z_H(t)$. Expanding the product gives $a_j(H,U)=\sum_{|S|=j}t(H[S],U)$. Since
\[
  t(H,\tfrac12+\epsilon U)+t(H,\tfrac12-\epsilon U)
   =2^{-m}\bigl(Z_H(2\epsilon)+Z_H(-2\epsilon)\bigr),
\]
the sign is decided by the first nonzero even coefficient of positive degree. A zero list gives equality. Write $T$ for the integral operator of $U$. Two incident edges contribute $\|T1\|_2^2$, and two independent edges contribute $(\int U)^2$. If $H$ contains adjacent edges, only directions with $T1=0$ can reach the later tests. We call these \emph{balanced}. Integrating out a leaf kills its term in a balanced direction. A leafless subgraph of at most $g$ edges is either $C_g$ or a union of odd cacti with bridges. Indeed, any other nontrivial block contains a theta graph, two of whose three paths have the same parity. Its even cycle is a proper edge subgraph of that block. Also, $t(C_g,U)=\operatorname{Tr}(T^g)>0$ for $U\ne0$ up to almost-everywhere equality.

Following \cite{HKKV}, a deck is of Class~I if every nonzero direction has a positive first nonzero even coefficient by order $g$. It is of Class~II if some direction has a negative first nonzero even coefficient by then. In Class~III all first nonzero entries through $g$ are positive and some nonzero direction makes every positive-order even coefficient through $g$ zero. We call such a direction \emph{flat through $g$}. Class~I certifies weak local commonness and Class~II rules it out. In the principal examples both decks are of Class~III. The two extensions of a common graph give opposite signs at order $g+2$ in a single, explicitly constructed direction.

\paragraph{History and scope.}
Goodman's triangle theorem gives the correct random-colouring lower bound for triangles \cite{Goodman}. Thomason disproved the corresponding clique conjecture in Ramsey multiplicity \cite{Thomason}; Jagger, Šťovíček and Thomason developed the theory for general subgraphs \cite{JST}. Franek and Rödl studied clique multiplicities under near-quasirandom perturbations \cite{FR}. Lovász's work on signed graphons and the local Simonovits--Sidorenko conjecture gave the one-colour setting for coefficient tests \cite{LS}. Csóka, Hubai and Lovász separated fixed-direction, uniform-norm and cut-norm notions and asked for a characterization of weak local commonness in the spirit of the one-colour theory \cite{CHL}. At fixed edge density, the one-colour criterion takes a particularly short form: a graph is weakly locally Sidorenko exactly when it is a forest or its girth is even \cite[\S16.5.3]{LNG}. Král’, Noel, Norin, Volec and Wei also discuss the uniform cut-norm classification \cite{KNNVW}.
Hancock, Král’, Krnc and Volec classified the initial even terms through degree twelve and proposed the two deck tests \cite[Theorems~18, 23 and~33, Section~8]{HKKV}. Their odd spectral moment constructions and their quadratic forms in rooted cycle densities are direct inputs and precedents for this work. In those classifications, the branches use only basic counts when a shortest even cycle is present. Fourteen is therefore the first possible even girth for a failure of the basic test.

\paragraph{Three ways to read the proofs.}
Section~\ref{sec:basic-counterexample} gives the smaller example first. Three cycles can be attached at a common root in a way invisible to all basic counts. Section~\ref{sec:principal} treats the stronger question. Its main identity is \eqref{eq:square}; the tasks are to realize its signed coefficients using honest graphs, attain equality in an actual kernel, and then change the next coefficient. Sections~\ref{sec:realise} and~\ref{sec:recognise} can be read independently of those constructions. They give two finite tests. The first allows independent data on each odd cycle length. The second searches among genuine step kernels for a negative coefficient that occurs after $g$. Sections~\ref{sec:forest-range}--\ref{sec:flat-spectrum} locate some of the limits of the phenomenon.

The earlier Proofs and People project \cite{P51} examines comparisons between notions of locality and includes a particular mixed-odd-cycle example. Our two deck questions and the finite decision procedure concern the fixed-direction notion throughout. Another project \cite{P52} uses local subgraph counts in a question about \emph{global} commonness. Its comparison of indistinguishable graphs is related in design, with different data and a different conclusion.

\section{Counterexamples to the basic-graph question at every even girth from fourteen}
\label{sec:basic-counterexample}

This section proves Theorem~\ref{thm:basic-counterexample}.

Recall that each connected component of a basic graph is a cycle or
two odd cycles joined by a path, where a path of length zero identifies
one vertex of each cycle. All subgraphs counted below are edge
subgraphs, with isolated vertices discarded.

The quadratic form in two rooted cycle functions below is closely related to the quadratic tests in the ten-edge classification of \cite[Theorem~23]{HKKV}. A three-cycle configuration supplies the new term.
\paragraph{The two graphs.}
Write $g=2D+E$ with $D\ge5$ odd and $E\in\{4,6\}$:
take $E=4$ if $g\equiv2\pmod4$ and $E=6$ otherwise.
An arm with parameters $(\ell,d)$ is a cycle $C_\ell$ attached at one
vertex to a path of $d$ edges. Its root is the other end of the path,
or the vertex of attachment when $d=0$. Use the three arms
\[
 A=(3,D-3),\qquad B=(5,D-5),\qquad L=(3,E-3).
\]
The total numbers of edges are $D,D,E$, respectively. Juxtaposition
means identification of arm roots at a single vertex. Define
\begin{align*}
 H_+&=C_g\sqcup 2(AB)\sqcup BB\sqcup AA\sqcup 2(AL),\\
 H_-&=C_g\sqcup 2(AB)\sqcup BB\sqcup AAL\sqcup 2A\sqcup L.
\end{align*}
Here a multiplicity indicates disjoint copies. In particular, at the
first value $g=14$ the arm stalk lengths are $2,0,1$.
The only even cycle in either graph is the displayed $C_g$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.02cm,y=1.02cm, every node/.style={font=\small}]
\node[anchor=east] at (0,0) {$H_+$};
\begin{scope}[shift={(1.6,0)}] \drawarm{180}{2}\drawarm{0}{2}\hub \end{scope}
\begin{scope}[shift={(5,0)}] \drawarm{180}{2}\drawarm{0}{1}\hub \end{scope}
\begin{scope}[shift={(8.3,0)}] \drawarm{180}{2}\drawarm{0}{1}\hub \end{scope}
\node[anchor=east] at (0,-1.4) {$H_-$};
\begin{scope}[shift={(1.6,-1.4)}] \drawarm{160}{2}\drawarm{20}{2}\drawarm{-90}{1}\hub \end{scope}
\begin{scope}[shift={(3.75,-1.4)}] \drawarm{0}{2}\hub \end{scope}
\begin{scope}[shift={(5.9,-1.4)}] \drawarm{0}{2}\hub \end{scope}
\begin{scope}[shift={(8,-1.4)}] \drawarm{0}{1}\hub \end{scope}
\end{tikzpicture}
\caption{The components exchanged at $g=14$. A teal vertex is the root of a star. Each row has four triangles on two-edge stalks and two on one-edge stalks. Each row has the same three connected pairs of triangles. Only the lower row has three triangles joined at one root. The shared components $C_{14}$, two copies of $AB$, and $BB$ are omitted.}\label{fig:basic}
\end{figure}
\paragraph{Checking the decks.}
The two graphs have $g+10D+2E$ edges each. In the part of the construction
that changes, each graph has four $A$ arms and two $L$ arms. All six terminal
triangles there are vertex-disjoint, since their stalks have positive
length. The pairs joined at a root consist of one $AA$ pair and two $AL$
pairs in either graph. Every connected two-cycle basic subgraph in this
part uses precisely such a pair and its entire connecting path. After
one pair is selected, any subset of the remaining four terminal triangles
can be selected disjointly from it, including the unused triangle in
the $AAL$ star. Thus the two changing parts have identical counts for
any basic subgraph with at most one connected two-cycle component. Two
such components require at least $2\min(2D,D+E)>g$ edges: the two
inequalities needed are $2D>E$ and $E>0$. This proves equality of the
counts of all basic subgraphs through $g$ edges in the changing parts.
Taking the disjoint union with the common part preserves these equalities,
by distributing the connected components of a basic subgraph between the
two parts. Finally each $j$-edge subgraph is counted
$\binom{m-j}{g-j}$ times inside the $g$-deck of an $m$-edge graph.
This proves the asserted equality in the precise deck convention of
the question.

\paragraph{The first distinguishing coefficient.}
For a bounded symmetric real kernel $U$ denote its integral operator
by $T$, its rooted $\ell$-cycle density by $r_\ell$, and its cycle
density by $q_\ell=\int r_\ell=t(C_\ell,U)$. Expand $t(H,1+tU)$ by
edge subsets. Weak local commonness asks that its even part, for each
$U$, have positive first nonconstant coefficient or be constant. This
uses the harmless rescaling of $1/2\pm\varepsilon U$ by $2$.

If $T1\ne0$, the coefficient of $t^2$ is positive: every adjacent
edge pair contributes $\|T1\|_2^2$, and every disjoint pair contributes
$(\int U)^2$. Hence assume $T1=0$. An edge selection with a vertex of
degree one then integrates to zero. A connected surviving selection in
a star is either a terminal cycle or a set of at least two full arms
joined at their root. Indeed, selecting part of a stalk or part of a
terminal cycle produces a leaf unless the selection is simply the whole
cycle without its stalk. Set
\[
 x=T^{D-3}r_3,\qquad y=T^{D-5}r_5,\qquad z=T^{E-3}r_3.
\]
Full arms sharing a root have density the integral of the product of
their corresponding functions.

If $q_3\ne0$, the first nonzero even coefficient is at order six and
is a positive multiple of $q_3^2$. If $q_3=0$ and $q_5\ne0$, all even
coefficients below ten vanish. The order-ten coefficient contains a
strictly positive multiple of $q_5^2$ from disjoint pentagons. When
$D>5$ these are the only terms that can contribute at this order.
When $D=5$ there is also $\int(x+y)^2$, since the two hosts have the
same pair counts. The $AL$ pairs have odd size $D+E\ge9$, and a
disjoint cycle added to one would bring its size above ten. Thus this
second case also gives a positive first even coefficient.

It remains to consider $q_3=q_5=0$. Up to order $g$ every selection
with a terminal cycle as a component gives zero. Any selection with two
connected pair components costs more than $g$. Each individual $AL$
pair has odd size. Hence the only potentially nonzero even coefficients
through $g$ are as follows:
\[
\begin{array}{c|cc}
 & [t^{2D}]&[t^g]\\ \hline
 H_+ & \displaystyle\int(x+y)^2 & q_g\\[2pt]
 H_- & \displaystyle\int(x+y)^2 & \displaystyle q_g+\int x^2z .
\end{array}
\]
The order-$2D$ entries use the counts of $AA$, $AB$ and $BB$,
namely $1,2,1$. The extra order-$g$ term uses all three arms of $AAL$.
For a nonzero $U$ the even trace $q_g=\sum_i\lambda_i(T)^g$ is
strictly positive. This proves that $H_+$ is weakly locally common.

\paragraph{A finite-step witness for the other graph.}
Here is an explicit way to impose $x+y=0$ while keeping the cubic
integral negative. Let $f=-\sqrt2$ on an interval of length $1/3$
and $f=1/\sqrt2$ on its complement. Thus $\int f=0$, $\int f^2=1$,
and $\int f^3=-1/\sqrt2$. Construct a finite-rank kernel having $f$
as a unit eigenfunction of eigenvalue $1$, and satisfying
\[
 T1=0,\qquad r_3=f,\qquad r_5=-f.
\]
To do this, on each of the two intervals $I$, of measure $p$ and
constant $f$-value $b$, choose additional eigenvalues $a_i$ satisfying
\[
 \sum_i a_i^3=p(b-b^2),\qquad \sum_i a_i^5=p(-b-b^2).
\]
Any real pair of prescribed sums is possible: the multiset consisting
of $2$ and thirty-two copies of $-1$ has power sums $(-24,0)$, and
$2$ with eight copies of $-1$ has power sums $(0,24)$. Scale the two
multisets separately by real numbers and take their union. For the
resulting eigenfunctions use pairwise orthogonal mean-zero signs on
$I$, each of magnitude $p^{-1/2}$ there and zero elsewhere; sufficiently
many Rademacher coordinates on a finite equipartition of $I$ suffice.
These functions are orthogonal to $f$ and to the constant. Set all
other eigenvalues to zero. For the resulting symmetric step kernel the
rooted density is $r_\ell=\sum_i\lambda_i^\ell f_i^2$ with the sum
over all its eigenmodes. The moment identities above therefore give
the claimed $r_3,r_5$. In particular $q_3=q_5=0$ and
$(x,y,z)=(f,-f,f)$.

For $0<a\le1$ put $U_a(s,t)=a^{-1}U(s/a,t/a)$ on $[0,a]^2$ and zero
elsewhere. For any connected graph $F$ with an edge this multiplies
$t(F,U)$ by $a^{v(F)-e(F)}$. Thus it preserves every cycle trace and
the vanishing of the order-$2D$ square (each two-cycle pair scales
by $a^{-1}$), and multiplies the three-arm term by $a^{-2}$. Choose
$a$ so small that the order-$g$ coefficient
$q_g+a^{-2}\int f^3$ is negative. This is one fixed bounded direction.
It proves failure of weak local commonness for $H_-$. Scaling this
kernel again by any sufficiently small positive scalar puts its entries
in $[-1,1]$ without changing the first nonzero coefficient's sign.

\paragraph{Two-connectivity.}
First add isolated vertices to equalize the vertex counts. In each graph
join every pair of original vertices by a new path of length $g+1$,
using a distinct set of new internal vertices for each path. The
result contains a spanning subdivision of a complete graph, so is
two-connected. A subgraph of minimum degree at least two that uses an
edge of a new path must contain that path completely, and thus has
more than $g$ edges. All basic counts through $g$, the shortest even
cycle length, and all balanced-kernel coefficients through $g$ are
unchanged. The common total edge count still agrees. The positive
order-two argument handles every unbalanced kernel as before,
completing the proof of Theorem~\ref{thm:basic-counterexample}.

\section{The principal-deck counterexamples}\label{sec:principal}
We prove Theorem~\ref{thm:main}. On the common zero set of the earlier tests, the degree-$g$ coefficient of a common graph $G$ will be a square. Squared expressions arising by gluing rooted graph functions belong to the reflection-positivity framework of Freedman, Lovász and Schrijver \cite{FLS}. Here we must realize the coefficients of a chosen operator square using edge subsets of one ordinary graph, including its negative cross terms. This extra requirement accounts for the chain construction.

\subsection{The expression to be realized}
Choose $L=5$ when $g\equiv2\pmod4$ and $L=6$ otherwise. Put
\[
 D=(g-2L)/4,\qquad k=2D+L=g/2,\qquad K=g+2.
\]
Then $D\ge(3a+9)/2$. The two terminal cycle lengths are $\ell_+=a$ and
$\ell_-=a+2$. For odd $s\ge3$ let $r_s$ be the rooted cycle density, with
one vertex fixed, and let $q_s=\int r_s=\Tr(T^s)$. Define
\[
 F_+=T^{D-a}r_a,\qquad F_-=T^{D-a-2}r_{a+2}.
\]
We first construct the common part on the locus
\begin{equation}\label{eq:locus}
 q_a=q_{a+2}=0,\qquad F_+=-F_-=f .
\end{equation}
We then show that its lower even coefficients force these equalities
in every direction still under consideration. Set $x_d=\langle f,T^df\rangle$,
including $x_0=\|f\|_2^2$.

Our symmetric polynomial and associated operator are
\begin{align}
 P(x,y)&=-(x+y)^{L-4}(4x^2-y^2)(x^2-4y^2)
       =\sum_{r=0}^L p_r x^ry^{L-r},\label{eq:P}\\
 c&=P(1,1)=9\cdot2^{L-4},\qquad
 R=\sum_{r=0}^L p_r (T^rf)\otimes(T^{L-r}f).
\end{align}
Here $\|\cdot\|_{\HS}$ is the Hilbert--Schmidt norm, and $u\otimes v$ sends $w$ to $u\langle v,w\rangle$. We have $p_0\ne0$.
All terms in the following identity have the same edge degree:
\begin{equation}\label{eq:square}
 \|T^k-R\|_{\HS}^2=
 \Tr(T^g)-2c\,x_{k+L}
 +\sum_{r,s=0}^L p_rp_s\,x_{r+s}x_{2L-r-s}.
\end{equation}
Indeed $\langle T^k,(T^rf)\otimes(T^{L-r}f)\rangle_{\HS}=x_{k+L}$,
and pairing two rank-one terms gives the displayed product. The
choice of $P$ will be used in Section~\ref{sec:equality} to attain
equality. For now its integer coefficients and the fact that the
two indices in each product sum to $2L$ are what matter.

\subsection{Realizing one signed product}
A barbell of total size $w$ has two disjoint terminal cycles of signs
$\sigma,\tau\in\{+1,-1\}$ joined at distinguished vertices by a path of
$w-\ell_\sigma-\ell_\tau$ edges. All the path lengths used below are
positive. If $w=2D+d$ then on \eqref{eq:locus} the density of the
whole barbell is
$\langle F_\sigma,T^d F_\tau\rangle=\sigma\tau x_d$.
On this locus no proper nonempty edge subset contributes to $Z$:
a leaf kills the term, and a bare cycle has zero density.

\begin{lemma}\label{lem:chain}
Let $i,j\ge0$ satisfy $i+j=2L$, and let $\delta\in\{+1,-1\}$.
There is a finite graph $B_{ij}^{\delta}$ whose only nonconstant even
term through degree $K$ on \eqref{eq:locus} is
$\delta x_i x_j t^g$ (with value zero allowed).
All nonconstant terms through $K$, of either parity, have degree
strictly greater than $K/2$. The construction allows either of two
choices of initial sign.
\end{lemma}

\begin{proof}
Take five disjoint cycles and join their distinguished vertices in a
chain by four internally disjoint paths. Both paths at an interior
cycle meet it at the same vertex. Number the cycles from $0$ to $4$.
Prescribe the sizes of the four single-gap barbells in order as
\[
  (w_1,w_2,w_3,w_4)=(2D+i,\,2D+i,\,2D+j,\,2D+j).
\]
Choose the sign $\sigma_0$ of the first cycle freely. Determine the
other four signs by prescribing $u_b=\sigma_{b-1}\sigma_b$ to be, in
order, $(+1,-1,\delta,-\delta)$. Path $b$ then has
$w_b-\ell_{\sigma_{b-1}}-\ell_{\sigma_b}$ edges.

\begin{center}
\begin{tikzpicture}[x=1.76cm,y=1cm,thick]
\draw[black!65] (0,0)--(4,0);
\foreach \i in {0,1,2,3,4}{
  \draw[teal!65!black] (\i,.29) circle (.29cm);
  \fill (\i,0) circle (2pt);
  \node[above,font=\small] at (\i,.62){$\sigma_{\i}$};}
\foreach \i/\lbl in {.5/{+1},1.5/{-1},2.5/{\delta},3.5/{-\delta}}{
  \node[below] at (\i,-.12){$\lbl$};}
\end{tikzpicture}

{\small The five upper labels are terminal signs. Each lower label is the product of its two adjacent signs.}
\end{center}

A nonzero selection on \eqref{eq:locus} uses whole paths and whole
cycles. In each run of selected paths the two end cycles must be
selected, and the intervening cycles may be selected or omitted.
This description uses that all contacts with a cycle occur at its
one distinguished vertex. Any partial cycle or path would create a
leaf. Extra bare cycles have density zero.

Write $A=a+2$ for the greatest terminal length. A selection of three
paths has single-gap sizes summing to at least $6D+2L$, since both $i$
and $j$ occur. If the paths form two separate runs, at most one shared
terminal can be counted twice and omitted, so the cost is at least
$6D+2L-2A>K$. If all three paths are consecutive and at least one
of the two interior cycles is retained, the cost is at least
$6D+2L-3A>K$: the retained cycle accounts for a saving of at most $A$,
and the other accounts for at most $2A$. The latter inequality follows
from $2D\ge3a+9$. Four paths cost at least $8D+4L-6A>K$, even if
all three interior cycles are omitted. The only possible three-path
term is therefore the barbell formed by a run of three consecutive
paths with both interior cycles omitted.

The four single-gap terms cancel, since the first two have the same
size and opposite signs, as do the last two. Two nonconsecutive
gaps can both be selected as disjoint components. The choices are
$(1,3),(1,4),(2,4)$, with products of signs $\delta,-\delta,\delta$.
Their total is exactly $\delta x_i x_j t^g$.

For each run of two or three consecutive gaps, omitting all interior
cycles gives a barbell of total size $W$, with endpoint sign product
equal to the product of its $u_b$'s. If $W\le K$, include in
$B_{ij}^{\delta}$ one separate barbell of the same total size and
opposite endpoint sign product. This exactly cancels the term on
\eqref{eq:locus}. Two positive terminals supply a positive sign, and
a positive and a negative terminal supply a negative sign. For the
two-gap run $b,b+1$, retaining the shared cycle instead gives size
$w_b+w_{b+1}-\ell_{\sigma_b}$, which is odd because $i,j$ have the
same parity. This accounts for every selection through $K$.

For two gaps, $W\ge4D-2A>K/2$ since $2D\ge3a+9$, $L\le6$ and
$a\ge3$. For three gaps, $W\ge6D+2L-4A\ge4D-2A$. Thus in multiplying
the chain polynomial by the correcting barbell polynomials, no product
of remaining nonconstant terms enters through $K$: the single-gap sum
of the chain is already zero. This proves both assertions.
\end{proof}

\subsection{The common graph and its lower tests}
Collect like terms in the last sum of \eqref{eq:square}, writing
it as $\sum_{i\le j}c_{ij}x_ix_j$ with $i+j=2L$.
For each $c_{ij}\ne0$, take
$|c_{ij}|$ copies of the graph in Lemma~\ref{lem:chain} with
$\delta=\operatorname{sign}(c_{ij})$ for \emph{each} initial sign. Add two copies of $C_g$ and
$4c$ mixed-sign barbells of total size $g$. Denote the disjoint union
by $G$. All components are unweighted ordinary graphs. Every cycle
apart from the two $C_g$'s is a terminal cycle. By the lemma and
\eqref{eq:square}, on \eqref{eq:locus} the even part satisfies
\begin{equation}\label{eq:host}
 \frac{Z_G(t)+Z_G(-t)}{2}
   =1+2t^g\|T^k-R\|_{\HS}^2 \pmod {t^{g+3}} .
\end{equation}
In particular the even coefficient at $g+2$ is zero. Odd remainders
from distinct component collections cannot interact at these orders
because each has degree greater than $K/2$.

We check which directions reach this identity. For a balanced kernel
with $q_a\ne0$, the first nonzero even coefficient is a positive
multiple of $q_a^2$ at order $2a$. If $q_a=0$ and $q_{a+2}\ne0$,
the first is a positive multiple of $q_{a+2}^2$ at $2a+4$. Indeed
the cycles of either length are disjoint, there are at least two of
each, and a selected component joining two cycles costs at least $2D>2a+4$.
For a chain this follows from its single-gap sizes and the preceding
bounds for longer runs. Bare cycles are the only other leafless
connected selections at these orders.

Assume both means vanish. Before the relation on $F_+,F_-$ has been
imposed, the first possible even contribution is at order $2D$.
Only single-gap barbells with gap parameter zero can contribute.
Indeed two-gap selections cost at least $4D-2(a+2)>2D$, and the
same lower bound holds for the correcting barbells. In each chain
the zero-parameter gaps occur as a pair of equal size with opposite
sign products. Reversing the initial sign reverses all five terminal
types, keeping the prescribed sizes. Across both initial signs, the
equal-sign pairs thus occur equally often as $(+,+)$ and $(-,-)$,
and the total mixed count equals their combined count. At least one
such pair of gaps occurs, since $c_{0,2L}=p_0^2+p_L^2>0$. The coefficient at $2D$
is therefore a strictly positive multiple of
\[
 \|F_+\|_2^2+2\langle F_+,F_-\rangle+\|F_-\|_2^2
 =\|F_++F_-\|_2^2.
\]
This proves that vanishing through $2D$ forces \eqref{eq:locus}.

\subsection{An actual direction attaining equality}\label{sec:equality}
Set $\lambda_1=1,\lambda_2=-1,\lambda_3=2,\lambda_4=-2$.
The polynomial $P$ vanishes at $(\lambda_i,\lambda_j)$ for $i\ne j$:
opposite eigenvalues of equal magnitude use $x+y$, and unequal
magnitudes use one of the two quadratic factors. On the diagonal
$P(x,x)=c x^L$.

We construct a finitely supported random vector $X$ with mean zero,
identity covariance and symmetric third moment tensor $M$ satisfying
\begin{equation}\label{eq:mom}
 \sum_j\lambda_j^a M_{ijj}=\lambda_i^a/\sqrt c,\qquad
 \sum_j\lambda_j^{a+2}M_{ijj}=-\lambda_i^{a+2}/\sqrt c
 \quad (1\le i\le4).
\end{equation}
For a symmetric cubic tensor the entries indexed $ijj$ can be freely
chosen as $(i,j)$ varies: when the indices differ the repeated one
identifies $j$. For each $i$ use just the two columns with eigenvalues
$1,2$, whose coefficient rows are $(1,2^a)$ and $(1,2^{a+2})$.
They are independent. Set all unspecified entries to zero, subject
to symmetry.

The span of symmetric pure cubes is the standard polarization principle for symmetric tensors \\cite{CGLM}. To realize any prescribed symmetric cubic tensor, write it by polarization
as $\sum_v d_v v^{\otimes3}$. Choose $\rho>0$ small enough that
$C=\rho\sum_v vv^{\mathsf T}\le I$. For each $v$, independently,
take the mean-zero two-point random variable $Y_v$ on the roots of
$y^2-(d_v/\rho)y-\rho=0$. Its variance is $\rho$ and its third moment
is $d_v$, by the equation. Explicitly, if $y_-<0<y_+$ are the two roots, give $y_+$ probability $-y_-/(y_+-y_-)$. Taking expectations of the quadratic relation, and then of that relation multiplied by $Y_v$, gives the two moments. If $S$ is a vector of four independent
uniform signs, independent of the $Y_v$, set
\[
 X=\sum_vY_v v+(I-C)^{1/2}S.
\]
Independence and centering give the desired covariance and third moments.

On the resulting finite probability space take the bounded symmetric kernel
\[
 U(x,y)=\sum_{i=1}^4\lambda_i X_i(x)X_i(y).
\]
It is equivalently a step kernel on intervals of the corresponding
probabilities. Its nonzero modes are the centered orthonormal $X_i$
with the stated eigenvalues. Hence $T1=0$ and every odd trace is zero.
For odd $\ell$, $r_\ell=\sum_j\lambda_j^\ell X_j^2$. Equation
\eqref{eq:mom}, and the fact that both stalk exponents are positive, give
\[
 f=F_+=-F_-=\frac1{\sqrt c}\sum_i\lambda_i^D X_i,\qquad
 x_d=\frac{\Tr(T^{2D+d})}{c}.
\]
In this basis the $(i,j)$ entry of $R$ is
$\lambda_i^D\lambda_j^D P(\lambda_i,\lambda_j)/c$, hence it equals
$\lambda_i^{2D+L}$ on the diagonal and zero elsewhere. Both operators
vanish on the orthogonal complement, so $R=T^k$ exactly. The kernel is
nonzero and its even coefficients in $G$ all vanish through $g+2$.

\subsection{Separating the graphs and matching the decks}
For $H_+$ add to $G$ a $C_{g+2}$ and two disjoint cycles of lengths
$a,a+2$. For $H_-$ add to $G$ a mixed-sign barbell of total size
$g+2$ and a matching of $2a+2$ edges. The added edge totals agree.
Both graphs have the same shortest cycle length of each parity as $G$.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=.85cm,every node/.style={font=\small}]
\definecolor{switchcol}{RGB}{12,99,98}
\node[anchor=east] at (-.25,1.05) {$H_+\setminus G$};
\node[anchor=east] at (-.25,-.35) {$H_-\setminus G$};
\foreach \y in {1.05,-.35}{
  \draw[thick,switchcol] (.55,\y) circle (.33);
  \draw[thick,switchcol] (2.8,\y) circle (.44);
  \node at (.55,\y) {$a$};
  \node at (2.8,\y) {\scriptsize $a+2$};
}
\draw[thick,switchcol] (5.3,1.05) circle (.56);
\node at (5.3,1.05) {\scriptsize $g+2$};
\draw[thick] (.88,-.35)--(2.36,-.35);
\node[font=\scriptsize,below] at (1.62,-.44) {$g-2a$ edges};
\node at (5.3,-.35) {$(2a+2)K_2$};
\end{tikzpicture}
\caption{The final switch. Circles represent entire cycles and are labelled by their lengths. Up to $g$ edges, a nonempty leafless selection on either row consists of the small cycles singly or together. The long cycle on the top row and the complete barbell on the bottom row first appear at $g+2$. The matching equalizes the edge totals.}\label{fig:switch}
\end{figure}

The extra components preserve the lower tests proved above. They add
only bare terminal cycles at the first two tests, and no new
order-$2D$ term once their means vanish. On \eqref{eq:locus}, the
positive addition has polynomial $1+t^{g+2}\Tr(T^{g+2})$. Thus
for $H_+$ a direction first reaching order $g$ either gives a
positive square there or, if the square vanishes, gives a strictly
positive trace at $g+2$ for every nonzero $U$. This proves weak local
commonness. On the direction from Section~\ref{sec:equality} the
negative addition has first nonzero even term
\[
 -x_{g+2-2D}\,t^{g+2}
 =-\frac{\Tr(T^{g+2})}{c}\,t^{g+2}.
\]
By \eqref{eq:host} this is also the first nonzero even term of $H_-$.

Through $g$ edges the nonempty leafless subgraphs of the positive
addition are precisely the individual terminal cycles and their disjoint
union. The same list, with the same multiplicities, holds for the
negative addition: using a joining-path edge in a leafless selection
would force the entire barbell of size $g+2$. The matching has no
nonempty leafless selection. As the common part is identical, every
leafless graph with at most $g$ edges has the same count in the two
graphs. A particular $j$-edge selection occurs in
$\binom{e(H)-j}{g-j}$ cards of the $g$-deck. Equal total edge counts
therefore give equal principal counts in the decks, as required.

For the $2$-connected version, first equalize vertex counts with
isolated vertices. For every pair of old vertices add a fresh path
of length $g+3$, all internal vertices new and pairwise disjoint.
Every leafless selection using one new edge uses all edges of its
path, so the balanced tests and the leafless counts through $g+2$ stay
the same. The added paths form a spanning subdivision of a complete
graph, which is $2$-connected. The new edge totals agree. This
completes the proof of Theorem~\ref{thm:main}.

\paragraph{The example at $g=46$.}
Take $a=3,D=9,L=5$ and $k=23$. Before the optional $2$-connected
completion, each graph has $739{,}028$ edges. On the rank-four direction
constructed above all even coefficients through degree $46$ vanish
in both graphs. At degree $48$ their coefficients are, respectively,
\[
 2(1+2^{48})\qquad\text{and}\qquad -\frac{2(1+2^{48})}{18}.
\]
The accompanying Python check enumerates the cycle and
path selections in each chain, multiplies the resulting polynomials
with integer arithmetic, and checks the prescribed square and the two
extensions. It can also write both graphs as edge lists.

\section{When two odd cycles suffice}\label{sec:range}

For even $j$ write
\[
 a_j(H,U)=\sum_{S\subseteq E(H),\ |S|=j}t(H[S],U),
\]
discarding isolated vertices. For a fixed bounded symmetric kernel $U$, these
are the coefficients of positive degree in the even part of $t(H,1+tU)$.
Thus the first nonzero coefficient determines the sign near zero.

\begin{lemma}
For every even $g\ge4$, $M>1$ and $\delta>0$, there is a bounded
symmetric kernel $V$ with constant row integral $1$, constant rooted
$\ell$-cycle density $M$ for each odd $3\le\ell<g$, and
$t(C_g,V)<1+\delta$.
\end{lemma}
\begin{proof}
By Hancock--Kr\'al'--Krnc--Volec, Lemma~8, there are finitely many real
numbers $b_i$ with $\sum_i b_i^\ell=M-1$ for each of these odd $\ell$
and $\sum_i b_i^g<\delta$. On a sufficiently large finite elementary
abelian $2$-group with uniform measure choose distinct nonconstant Walsh
characters $\chi_i$ and set
\[
 V(x,y)=1+\sum_i b_i\chi_i(x)\chi_i(y).
\]
The constant eigenfunction has eigenvalue $1$, and $\chi_i$ has eigenvalue
$b_i$. Since each character has square $1$ pointwise, the diagonal of the
$\ell$th operator power is the constant $1+\sum_i b_i^\ell$. This gives
all assertions.
\end{proof}

\begin{proposition}
Let $H$ have shortest even cycle length $g<\infty$. Suppose that for
each even $2\le j\le g$ all $j$-edge subgraphs of minimum degree at least
two other than $C_g$, if any, have the same number $k_j$ of odd-cycle
blocks. Then either some bounded symmetric kernel has a negative first
nonzero coefficient through order $g$, or every nonzero bounded symmetric
kernel has a positive first nonzero coefficient through order $g$.
Consequently the principal counts in the $g$-deck decide weak local
commonness under this hypothesis.
\end{proposition}
\begin{proof}
As $H$ contains a pair of incident edges, $a_2(H,U)>0$ unless $U$ has
zero row integrals almost everywhere: copies of the two-edge path and
matching contribute respectively $\|T_U1\|_2^2$ and $(\int U)^2$.
For a kernel with zero row integrals every edge subgraph having a leaf
contributes zero. Any surviving subgraph through degree $g$ other than
$C_g$ has only bridges and odd cycles as blocks. Indeed a $2$-connected
block other than an edge or a cycle contains a theta, hence an even cycle
on a proper subset of its edges.

Assume a nonzero kernel $U$ has $a_j(H,U)=0$ for every even $j\le g$.
Take $V$ from the lemma with $0<\delta<M-1$. Every graph $F$ consisting
of bridges and odd-cycle blocks of lengths less than $g$ satisfies
$t(F,V)=M^{k(F)}$, where $k(F)$ counts the cycle blocks. This follows by
successively integrating leaf blocks, with factors $1$ and $M$ respectively,
and then multiplying over components. The tensor kernel $U\otimes V$
has zero row integrals, and homomorphism densities multiply under tensor
products. The same multiplicativity is central to tensor-power arguments in graph norm inequalities \\cite{Hatami}. Therefore its even coefficients of degree less than $g$ are
again zero. Let $N>0$ count the copies of $C_g$ in $H$. At degree $g$,
the cycle contributes $N t(C_g,U)>0$, since
$t(C_g,U)=\tr(T_U^g)>0$ for nonzero symmetric $U$. Thus there is a
noncycle term, $k_g\ge1$, and
\[
 a_g(H,U\otimes V)=N t(C_g,U)\big(t(C_g,V)-M^{k_g}\big)<0.
\]
This proves the dichotomy. For a $j$-edge graph $F$, its total count
in the $g$-deck is its count in $H$ multiplied by
$\binom{|E(H)|-j}{g-j}$. The multiplier is positive and independent of
$F$, so deck counts determine the signs and zeros at each degree.
\end{proof}

\begin{theorem}
Let $H$ have shortest even cycle length $g<\infty$ and shortest odd
cycle length $h$, with $h=\infty$ if it has no odd cycle.
If $g<3h+1$, the basic counts in its $g$-deck determine whether $H$ is
weakly locally common. Thus Problems~1 and~2 of Hancock--Kr\'al'--Krnc--Volec
both have affirmative answers in this range.
\end{theorem}
\begin{proof}
An even-sized subgraph with at least three odd-cycle blocks uses at
least $3h+1$ edges, since $3h$ is odd. A nonempty leafless subgraph
whose blocks are bridges and odd cycles, and which has only one cycle
block, consists of that cycle and has odd size. Hence every surviving
noncycle subgraph in the proposition has exactly two odd-cycle blocks.
These form two disjoint cycles or two cycles joined by a path of
possibly zero length, so every such graph is basic. The presence of
each odd cycle of length less than $g$ is detectable in the basic deck.
Consequently a second graph with the same $g$ and the same basic counts
also satisfies the range hypothesis, even if both graphs have no odd
cycle of length less than $g$.
\end{proof}

\subsection{An elementary multiplier and the range $g\le4h+2$}
The sharper bound in Theorem~\ref{thm:forest-range} uses finite type data and cumulants. The following shorter argument already treats the range $g\le4h+2$ and explains why components with an odd number of bridges receive different weights.
For a graph $F$ whose blocks are bridges and odd cycles, let $k(F)$ count
its cycles and let $o(F)$ count its components containing an odd number
of bridges.
\begin{lemma}\label{lem:parity}
For $M>1$ and $\eta>0$ there is a bounded symmetric kernel $V$ satisfying
\[
 t(F,V)=M^{k(F)-o(F)},\qquad t(C_g,V)<2+\eta
\]
for all such $F$ with odd cycle lengths below $g$.
\end{lemma}
\begin{proof}
Use two blocks indexed by $s\in\{-1,1\}$, of measures $p_s=(1+s/M)/2$.
On a space of total measure one first construct $K_s$ with row integral
$s$, constant rooted $\ell$-cycle density $Mp_s$ for each odd
$3\le\ell<g$, and $t(C_g,K_s)<1+\eta/2$. Set
\[
 K_s(x,y)=s+\sum_i b_i\chi_i(x)\chi_i(y)
\]
on a large finite elementary abelian two-group with distinct nonconstant
Walsh characters $\chi_i$. By \cite[Lemma~8]{HKKV} choose $b_i$ with
$\sum_i b_i^\ell=Mp_s-s^\ell$ for these odd $\ell$ and
$\sum_i b_i^g<\eta/2$. The characters have square one, so the spectral
expansion of the rooted densities gives the desired constants.

On block $s$ place $p_s^{-1}K_s$, rescaled spatially to the block;
put zero between blocks. In a connected cactus with $k$ cycles and
$b$ bridges, integration of each leaf block for $K_s$ gives $Mp_s$ for
a cycle and $s$ for a bridge. The block scaling supplies
$p_s^{v(F)-e(F)}=p_s^{1-k}$. Summing over the two blocks gives
$M^k\sum_s p_s s^b$, equal to $M^k$ for even $b$ and $M^{k-1}$
for odd $b$. Multiply over components. Since $v(C_g)=e(C_g)$, the
even cycle density is the sum of the two unscaled block densities.
\end{proof}

Suppose $U\ne0$ is flat through $g$ and every leafless even-sized
odd cactus $F\subseteq H$ with $e(F)\le g$ and $t(F,U)\ne0$ has
$k(F)-o(F)=2$. Here an odd cactus may be disconnected. Take $M=2$
and $0<\eta<1$ in Lemma~\ref{lem:parity}. The tensor product
$U\otimes V$ is balanced, its coefficients below $g$ still vanish, and
\begin{equation}\label{eq:gain}
 a_g(U\otimes V)=s_H(C_g)t(C_g,U)\big(t(C_g,V)-4\big)<0 .
\end{equation}
Here $s_H(C_g)$ counts copies, graph densities multiply under tensor
products, and $t(C_g,U)=\tr(T^g)>0$ for every nonzero symmetric $U$.

\begin{theorem}\label{thm:range}
Let $h$ be the length of the shortest odd cycle, with $h=\infty$ in the
bipartite case. If $g\le4h+2$, the $g$-deck is of Class I or II.
In particular Problem~1 has an affirmative answer throughout this range.
\end{theorem}
\begin{proof}
Consider a flat nonzero $U$. A nonempty leafless odd cactus of even size
cannot have only one cycle. If it has two, they are disjoint or connected
by an even-length path (including length zero), so $k-o=2$. If it has
three cycles, it has an odd number of bridges. At most one component can
have bridges, since any leafless component with a bridge has at least two
cycles. Thus $o=1$ and again $k-o=2$. Five cycles exceed the edge budget.
In the bipartite case there are no odd cacti to consider.

If a relevant $F$ has four cycles then $g\ge4h$. Its cycle lengths are all
$h$, or three are $h$ and one is $h+2$. If $H$ contains two $h$-cycles
meeting in exactly one vertex, then $r_h=0$ almost everywhere. Indeed
$a_{2h}=0$ sums nonnegative multiples of $q_h^2$ and $\int r_h^2$, the
latter with positive multiplicity. Our four-cycle $F$ has a terminal
$h$-cycle and therefore $t(F,U)=0$. To see this, a component having
several cycles has at least two leaf blocks, both cycles by leaflessness;
a single-cycle component is a bare cycle. At most one of all the cycle
blocks is longer than $h$.

Assume now that no two $h$-cycles meet in just one vertex. If an
$h$-cycle and an $(h+2)$-cycle meet in just one vertex, the deck is
already of Class II. Use \cite[Lemma~9]{HKKV} with cutoff $g-1$ to
choose a balanced kernel with $r_h=f,\ r_{h+2}=-f$, all other odd profiles below $g$ zero, and $Tf=0$ for a mean-zero unit function $f$. Equivalently, use Lemma~\ref{lem:realization} with $A=0$, two equally weighted types, and the cycle arrays $\sum_i f(x_i)$ at $h$ and $-\sum_i f(x_i)$ at $h+2$. For this new kernel, through order $2h+2<g$ only two-cycle graphs
can contribute at even positive orders. Disjoint cycle pairs vanish.
Two $h$-cycles joined by a two-edge path give $\|Tf\|^2=0$. Each
touching mixed pair gives $-1$ at $2h+2$, with all earlier coefficients
zero.

We may thus exclude both kinds of touching pairs. The four cycles in
$F$ are vertex-disjoint, as any two cycle blocks in a cactus intersect
in at most one vertex. The presence of disjoint $h$-cycles gives
$q_h=0$ from $a_{2h}=0$. If one cycle has length $h+2$, the edge budget
allows no bridges and a bare $h$-cycle kills the term. If all have
length $h$, there are at most two bridges. Avoiding a bare $h$-cycle
requires two separate pairs, each connected by one bridge. Then $k=4$
and $o=2$. Equation~\eqref{eq:gain} now applies. The hypothesis on
$h$ is visible in the principal deck since all odd cycles of length
below $g$ are detected.
\end{proof}

\subsection{An explicit classification for bouquets and disjoint cycles}
A particular disjoint family in \cite{P51} consists of copies of $C_3\sqcup C_5$. The same calculation gives a complete criterion with arbitrary length multiplicities, including for cycles meeting at a single root.
\begin{proposition}\label{prop:bouquet}
Take odd cycles, and either identify a vertex of each at a single common
root, or leave all the cycles in distinct components. Trees may be attached
at individual vertices and forest components added. The resulting graph
is weakly locally common if and only if every cycle length smaller than
the largest occurs at least twice.
\end{proposition}
\begin{proof}
A direction with nonzero row sums gives a positive two-edge coefficient,
so assume the kernel is balanced. Any selected edge of an attached tree
leaves a degree-one vertex in the selected subgraph, possibly after
choosing the leaf furthest from the attachment. With the forest edges omitted, each proper nonempty selection from a single cycle is a
union of paths, and at least one of their endpoints is away from its only
attachment to other cycles. Consequently the one-colour polynomial is
\[
 \int \prod_j (1+t^j r_j(x))^{n_j}\,dx
\]
for a bouquet, where $n_j$ counts the cycles of length $j$. For disjoint
cycles the same formula holds after replacing each $r_j$ by the constant
$q_j=\int r_j$. Forest components may be ignored in both formulas.

Let $j$ be the least occurring length whose profile is nonzero. If there
is none, the polynomial equals one. If $n_j\ge2$, the first nonconstant
even coefficient is at $2j$ and equals $\binom{n_j}{2}\int r_j^2>0$,
with the same constant-profile convention for disjoint cycles. If the
only active length is the largest and it occurs once, the even part
is identically one. This proves sufficiency.

Suppose a length $i$ smaller than the largest has $n_i=1$, and pick
any occurring length $j>i$. Prescribe constant profiles $r_i=1$,
$r_j=-1$, and $r_k=0$ for all other occurring lengths. These are realised
by a balanced kernel $\sum_h b_h\chi_h(x)\chi_h(y)$ with distinct
nonconstant Walsh characters, choosing the odd power sums of the $b_h$
by \cite[Lemma~8]{HKKV}. Equivalently, apply Lemma~\ref{lem:realization}
on one type with $A=0$ and even cutoff larger than every cycle length.
Now the polynomial is $(1+t^i)(1-t^j)^{n_j}$. Its first nonconstant
even coefficient is $-n_j$ at degree $i+j$, which gives necessity.
\end{proof}

\section{Realising prescribed odd-cycle tensors}\label{sec:realise}

Let $I$ be a finite set of types with positive probability weights $p_i$.
For a bounded real symmetric kernel $U$ on a probability space partitioned
into these types, its conditional density on the cycle word
$\mathbf i=(i_1,\ldots,i_s)$ is obtained by putting vertex $j$ in type
$i_j$ and integrating against the conditional probability measures. We will
also hold the point at vertex 1 fixed and integrate only vertices
$2,\ldots,s$. The strength of the following statement lies in achieving
the same value for every point in the first type. A prescribed tensor
$Q_s:I^s\to\mathbb R$ is called dihedrally invariant if it is invariant
under cyclic shifts and reversal.

\begin{lemma}\label{lem:realization}
Let $g\ge4$ be even, $A=(A_{ij})_{i,j\in I}$ be real symmetric, and
$\delta>0$. For each odd $s$ with $3\le s<g$, let $Q_s$ be a real,
dihedrally invariant tensor on $I^s$. There is a finite weighted space
with type probabilities $p_i$ and a bounded real symmetric step kernel
$U$ on it with the following properties.
\begin{enumerate}
\item At each point of type $i$, the mean of the corresponding row of
$U$ over the conditional measure of type $j$ is $A_{ij}$. In particular,
$U$ is balanced if $\sum_j p_j A_{ij}=0$ for all $i$.
\item For every odd $s$ as above, the conditional density of the cycle
word $\mathbf i$, with any one point held fixed in its prescribed type,
is exactly $Q_s(\mathbf i)$.
\item $t(C_g,A)\le t(C_g,U)<t(C_g,A)+\delta$, where $A$ is viewed as
the kernel on the weighted type space.
\end{enumerate}
\end{lemma}

\begin{proof}
The scalar moment lemma in \cite[Lemma~8]{HKKV} controls odd traces; their Lemma~9 prescribes rooted data. Here each orbit of complete cyclic words in the types gets its own correction. We describe the extension explicitly. The finite-group second moment below is an instance of matrix-coefficient orthogonality \cite{Serre}. For a
positive integer $r$, let $\mathcal G_r$ be the finite group of signed
permutation matrices of order $r$, with uniform probability measure.
A random $h\in\mathcal G_r$ satisfies
\[
 \mathbb E h_{ab}=0,\qquad
 \mathbb E h_{ab}h_{cd}=r^{-1}\mathbf 1_{a=c}\mathbf 1_{b=d},
 \qquad h^{\mathsf T}h=1_r .
\]
Choose a finite collection of coordinates $\alpha$, each with its own
group $\mathcal G_{r_\alpha}$ and real $r_\alpha\times r_\alpha$
matrices $B^\alpha_{ij}$ satisfying
$B^\alpha_{ji}=(B^\alpha_{ij})^{\mathsf T}$. Use independent group
coordinates at each point, so that a point is $(i,h)$ with
$h=(h_\alpha)_\alpha$. Put
\[
 U((i,h),(j,k))
   =A_{ij}+\sum_\alpha r_\alpha
      \tr\!\left(h_\alpha B^\alpha_{ij}k_\alpha^{\mathsf T}\right).
\]
The zero first moment gives the asserted conditional row means.
Condition on all types in a cycle and integrate the group coordinates
at its internal vertices, holding the first point fixed. Adjacent edge
factors arising from different coordinates have zero conditional
integral, as does a coordinate factor next to a constant factor.
Two successive factors from the same coordinate contract by matrix
multiplication: for fixed $h,k$, the second-moment identity gives
\[
 \mathbb E_u\left[
 r\tr(hBu^{\mathsf T})\,r\tr(uDk^{\mathsf T})\right]
   =r\tr(hBDk^{\mathsf T}).
\]
Finally $h^{\mathsf T}h=1_r$. Thus the conditional rooted value for
every $s\ge3$, even or odd, is independent of the group coordinates at
the root and equals
\begin{equation}\label{eq:conditional-word-traces}
 \prod_{j=1}^{s} A_{i_j i_{j+1}}+
 \sum_\alpha r_\alpha\tr\!\left(
    B^\alpha_{i_1 i_2}\cdots B^\alpha_{i_s i_1}\right),
 \qquad i_{s+1}=i_1 .
\end{equation}

It remains to choose the coordinates. Treat the odd lengths $s<g$ in
increasing order, treating each dihedral word orbit at length $s$ once.
For its representative $(i_1,\ldots,i_s)$ take a copy of the abstract
cycle $C_s$ on positions $1,\ldots,s$, labelling position $u$ by $i_u$.
Define matrices $B_{ab}$ of order $s$: their $(u,v)$ entry is 1 if
$u,v$ are neighbours in this cycle and their respective labels are
$a,b$, and is 0 otherwise. Then
$\tr(B_{j_1j_2}\cdots B_{j_dj_1})$ counts closed walks in this
abstract cycle with the indicated sequence of labels. No closed odd
walk has length smaller than $s$. At length $s$, every closed odd walk
traverses the entire cycle in one of the two directions. Its sequence
of labels therefore lies in exactly the prescribed orbit, on which
the trace is a positive constant, including when the word has a
nontrivial stabiliser. Let $b$ be this constant multiplied by $s$,
as required by \eqref{eq:conditional-word-traces}.

For example, the word $(i,i,j)$ with $i\ne j$ labels a triangle. For this ordered word there are two matching closed walks, and for $(i,i,i)$ there are none. Thus its correction coefficient is $b=3\cdot2=6$. This illustrates why identifying type labels does not identify the three vertices of the auxiliary cycle.

Let $d_0$ be the difference between the prescribed and current tensor
value on this orbit. If $d_0\ne0$, add $N$ independent copies of this
coordinate, all with matrices $a B_{ij}$, where $a$ is the real solution
of $Nba^s=d_0$. This corrects the orbit exactly and leaves all previously
corrected orbits unchanged. Its contribution in absolute value to the
averaged $g$-cycle density is at most
\[
 N|a|^g\,
 \max_{\mathbf j\in I^g}
 s\left|\tr(B_{j_1j_2}\cdots B_{j_gj_1})\right|.
\]
The bound tends to zero as $N\to\infty$, since $g>s$. The contribution
is nonnegative, since the unscaled matrices have nonnegative entries and
$g$ is even. There are finitely many prescribed orbits, so choose $N$
at each stage to keep the total contribution strictly below $\delta$.
This proves all assertions. The finite weighted space can equally be
represented by subintervals of $[0,1]$.
\end{proof}

For a cactus with its vertex types specified, the odd-cycle tensors and
edge entries can be used directly to compute its conditional density
when all cycle lengths are covered by the lemma. Root each component at
an arbitrary vertex. Removing a leaf block multiplies the remaining
integrand by $A_{ij}$ if it is an edge, or by its prescribed word value
$Q_s$ if it is an odd cycle. Either factor is independent of the group
coordinates of the attaching vertex. Repeating and averaging the type
assignments with their product weights gives the full homomorphism
density.

\section{A finite recognition criterion for every graph}\label{sec:recognise}

We give two finite tests involving only polynomial equations and inequalities
whose coefficients can be computed from the input graph. Their size bounds
are intended to establish termination. Write $m=e(H)$ and discard isolated
vertices. If $H$ is a matching, then its two monochromatic densities are
powers of the two edge densities, so convexity gives global commonness.
Assume henceforth that $H$ contains two adjacent edges, and put
\[
 D=1+(4m+2)2^m,\qquad L=\max\{2,m\},\qquad
 N=1+\binom{D+L}{L}.
\]
For a bounded symmetric real kernel $U$, let
\[
 a_j(U)=\sum_{\substack{S\subseteq E(H)\\|S|=j}}t(H[S],U),
\]
where $H[S]$ has edge set $S$ and isolated vertices may be discarded.
These are the coefficients for the normalization $t(H,1+tU)$.
We call an ordered list \emph{negative} if its first nonzero entry is
negative. The zero list does not qualify. Failure of weak local commonness
is equivalent to negativity of the list $a_2(U),a_4(U),\ldots$ for some $U$.
The two-edge coefficient is a sum of a positive multiple of
$\|T_U1\|_2^2$ and a nonnegative multiple of $(\int U)^2$.
Thus one can restrict attention to balanced kernels, meaning $T_U1=0$.

\paragraph{The finite data.}
Let $g$ denote the length of the shortest even cycle in $H$, with $g=\infty$
if there is none. A test model consists of at most $N$ types with probabilities
$p_i>0$, a symmetric matrix $A$ satisfying $\sum_jp_j A_{ij}=0$, and,
for every odd $3\leq l\leq m$ with $l<g$, a real array
$Q_l(i_1,\ldots,i_l)$ invariant under rotations and reversals of the
indices. For a graph $F$ whose blocks are bridges and odd cycles,
define $b(F)$ by assigning independent types to its vertices and averaging
the product of $A_{ij}$ over its bridges and of the corresponding $Q_l$
over its cycle blocks. We use this notation only when all the relevant
arrays are present. Also set
\[
 b(C_g)=\sum_{i_1,\ldots,i_g}p_{i_1}\cdots p_{i_g}
 A_{i_1i_2}\cdots A_{i_gi_1}\qquad(g<\infty).
\]
This is the $g$-th power trace of the operator with kernel $A$ on the
weighted type space.

For $j\leq\min\{m,g\}$ define $b_j$ by summing $b(H[S])$ over
$j$-edge subsets whose nonisolated vertices all have degree at least two;
all other subsets are assigned zero. This defines every required term.
Indeed a nontrivial 2-connected block other than a cycle contains a theta:
a cycle together with a chord or with a path meeting it only at two
distinct ends. Two of the theta's three paths have the same parity, giving
an even cycle. Thus a graph with no even cycle has only bridges and odd
cycles as blocks. A subgraph of $H$ with at most $g$ edges that contains
an even cycle must consist of a single $C_g$ after isolated vertices
are removed.

\paragraph{The tests.}
\begin{enumerate}
\item Search over the finite data above for which
$(b_2,b_4,\ldots,b_{2\lfloor\min(m,g)/2\rfloor})$ is negative.
\item If $g<\infty$, also search over balanced symmetric step kernels on at
most $N$ types for one whose \emph{actual} list
$(a_2,a_4,\ldots,a_{2\lfloor m/2\rfloor})$ is negative. In this test all
edge factors use the entries of the step kernel.
\end{enumerate}

\begin{theorem}[Finite recognition]\label{thm:recognition}
A finite graph containing two adjacent edges is weakly locally common
if and only if neither applicable search succeeds. Each search is decidable
in the first-order theory of the reals.\end{theorem}

\paragraph{Realization of negative finite data.}
Lemma~\ref{lem:realization} (using any even cutoff greater than $m$ if $g=\infty$) gives, for any finite data and
$\eta>0$, a balanced bounded kernel on a refinement of the type space. All
densities of the bridge-and-odd-cycle block graphs under consideration are
exactly $b(F)$. When $g<\infty$, the density of $C_g$ is between $b(C_g)$
and $b(C_g)+\eta$. Consequently a negative list in the first test is an
actual witness. If its first negative entry has index $g$, take $\eta$
small enough that $s_H(C_g)\eta<-b_g$, where $s_H(C_g)$ is the number of
$g$-edge subsets giving $C_g$. The second test provides actual witnesses
directly. Kernels of arbitrary finite essential bound are admissible:
one can rescale the perturbation parameter to produce graphons on a
neighbourhood of zero.

\paragraph{Compression of a bounded witness.}
Fix a bounded balanced $U$, and write $T=T_U$. On its original probability
space take $A=U$ and
\[
 Q_l(x_1,\ldots,x_l)=\prod_{s=1}^l U(x_s,x_{s+1}),\qquad x_{l+1}=x_1 .
\]
The block product now gives the actual density of each cactus. We construct
an orthogonal projection $P$ of rank at most $D$ such that replacing
$A$ by the kernel of $PTP$ and each $Q_l$ by $P^{\otimes l}Q_l$ leaves
all these block products unchanged.

For each relevant edge subset with no degree-one vertex, other than $C_g$,
choose a root vertex in each component. The incidence graph of the vertices and blocks of each such component is a tree. The evaluation below is the sum--product recursion on a tree factor graph \cite{KFL}. The choice to retain all its incoming and outgoing functions is what lets compression preserve the evaluation. Evaluate it toward the
root. A vertex sends the product of all the messages from its child blocks;
the empty product is $1$. A bridge sends its incoming vertex function
through $T$. An $l$-cycle sends the function obtained by integrating its
array $Q_l$ against the $l-1$ incoming vertex functions, leaving its parent
coordinate free. The integral of the final product at the root is the
component density. \begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.05cm,y=.85cm,every node/.style={font=\small}]
\draw[thick,teal!70!black] (-.65,0)--(.65,0)--(.93,-.76)--(0,-1.30)--(-.93,-.76)--cycle;
\draw[thick] (-.65,0)--(-1.53,.13)--(-1.29,.85)--cycle;
\draw[thick] (.65,0)--(1.84,.42);
\draw[thick] (2.21,.42) ellipse (.37 and .45);
\foreach \x/\y in {-.65/0,.65/0,1.84/.42} \fill (\x,\y) circle (1.65pt);
\node[above] at (-.56,.06) {$X_1$}; \node[above] at (.60,.08) {$X_2$};
\node at (0,-.59) {$Q_5$};
\node[left] at (-1.50,.56) {$C_3$}; \node[right] at (2.59,.43) {$C_7$};
\end{tikzpicture}
\caption{Evaluating a tree of blocks. Average the rooted triangle at $X_1$ to get $r_3(X_1)$. Average the heptagon and then its bridge to get $(Ar_7)(X_2)$. The final average is $\mathbb E[Q_5(X_1,\ldots,X_5)r_3(X_1)(Ar_7)(X_2)]$. This explains why the finite model allows a cycle array with several arguments and why preservation of the incoming functions suffices.}\label{fig:message}
\end{figure}

Let $V$ be the span of $1$, all block outputs, and all
vertex products in these evaluations, including the final products.
All are bounded. Each subgraph has at most $2m$ nonisolated vertices
and at most $m$ blocks, and there are at most $2^m$ edge subsets, giving
$\dim V\leq D$. Let $P$ be its orthogonal projection. On any incoming tuple
of vertex functions, projecting all the arguments of a block tensor
projects the output by $P$ since the incoming functions belong to $V$.
The original output also belongs to $V$. Induction from the leaves now
shows that every message is preserved. The symmetry requirements survive
because we apply the same $P$ in every argument, and $PTP1=0$ since $P1=1$.

It remains to replace the projected data by finite types. Take a real
orthonormal basis $z_1,\ldots,z_d$ of $V$, using bounded representatives.
The projected kernels are finite sums of products of basis functions, one
per argument. The joint law of $z=(z_1,\ldots,z_d)$ has bounded support.
Its moments through degree $L$ are attained by a probability distribution
on at most $1+\binom{d+L}{L}$ points: apply Carath\'eodory's theorem to the
vector of monomials on the compact closure of the range of $z$. This is the bounded-support cubature argument underlying Tchakaloff\textquoteright s theorem \cite{BT}.
Evaluate the projected kernel and arrays on these points using their
basis expansions. The resulting probabilities and arrays are the claimed
finite model. Indeed at each vertex a block product has polynomial degree
at most the number of incident blocks, hence at most $m$. Cubature
preserves the full integral. First moments preserve the balanced row
condition (the coefficient matrix of $PTP$ annihilates the vector of
basis means). Second moments preserve orthonormality, so the $g$-th
operator trace of the compressed bridge matrix is preserved as well.

\paragraph{The strict trace inequality.}
When $g<\infty$ the preceding model has $b_j=a_j(U)$ for even $j<g$
and
\[
 b_g=a_g(U)-s_H(C_g)\bigl(\operatorname{Tr}(T^g)
                 -\operatorname{Tr}((PTP)^g)\bigr).
\]
The subtracted term is nonnegative and is strictly positive unless
$T=PTP$. Here are details for the strictness. Put $k=g/2$.
On $V$ one has $(PTP)^2\leq PT^2P$ as quadratic forms. The
min--max principle for their ordered eigenvalues gives
\[
 \operatorname{Tr}((PTP)^{2k})
 \leq \operatorname{Tr}((PT^2P)^k)
 \leq \operatorname{Tr}(PT^{2k}P).
\]
For the second inequality take an orthonormal eigenbasis of $PT^2P$
in $V$ and apply scalar Jensen to the spectral measure of $T^2$ at each
basis vector. The difference between $\operatorname{Tr}(T^{2k})$ and
the last trace is the sum of $\|T^k e\|_2^2$ over a basis of $V^\perp$.
If it is zero, $T$ vanishes on $V^\perp$ because $T$ is self-adjoint.
Then $T=PTP$. All traces exist since $T$ is Hilbert--Schmidt.

\paragraph{Exhaustion of the witnesses.}
If a balanced witness first has a negative coefficient before $g$ or
at $g$, compression gives a successful first test. This covers all
witnesses when $g=\infty$. If the negative coefficient occurs later than
finite $g$, then every tested coefficient through $g$ vanishes for $U$.
The strict trace inequality gives a successful first test unless $T=PTP$,
in which case $T$ has rank at most $D$. In the latter case choose real
orthonormal nonzero-eigenvalue eigenfunctions $u_h$ and eigenvalues
$\lambda_h$, so that
$U(x,y)=\sum_h\lambda_hu_h(x)u_h(y)$ almost everywhere. The eigenfunctions
are bounded since $u_h=\lambda_h^{-1}T u_h$ and $U$ is bounded.
Apply the preceding finite cubature to the vector $(u_h)_h$.
A homomorphism density of any edge subset of $H$ uses moments of degrees
at most $\Delta(H)\leq L$ at each vertex. The finite kernel
$\sum_h\lambda_hu_h(x)u_h(y)$ on these types therefore preserves every
$a_j$. It is balanced because each eigenfunction has mean zero.
This is a successful second test, proving the theorem.
Finally, the bounds on the numbers of types, on arities, and on the number
of coefficients are explicit. All displayed finite expectations are
polynomials with integer coefficients in their probabilities and array
entries. Testing the sign of the first nonzero coefficient is a finite
disjunction of systems of polynomial equalities and strict inequalities,
to which real quantifier elimination applies \cite{BPR}.

\subsection*{Finite witnesses}
Every failure of weak local commonness therefore has a finite weighted step witness. Moreover there is a computable uniform bound $K(m)$ on the number of steps needed for an $m$-edge graph. To obtain one, enumerate the finitely many such graphs up to isolated vertices and run the recognition theorem on each. For every graph classified negatively, search successively over the number of steps, using real quantifier elimination for each size. The proved finite-witness property makes each search terminate. Taking the largest size found gives $K(m)$ (take $1$ if the list is empty). This bound is for computability; the explicit tests in Section~\ref{sec:recognise} already decide an individual graph without computing $K(m)$.

The negative graph of Theorem~\ref{thm:main} shows that the second search is essential in this formulation: its truncated coefficients have no negative first nonzero entry, whereas its full list does in the rank-four direction.

\section{A range theorem from centered cycle tensors}\label{sec:forest-range}
Let $g<\infty$ be the shortest even cycle length of $H$, and let $h$ be its
shortest odd cycle length, with $h=\infty$ in the bipartite case.
We use the finite bridge matrix and cycle arrays of Section~\ref{sec:recognise}. An even cycle is evaluated by the trace of a matrix power. Each remaining connected leafless subgraph is a tree of blocks, to which the following coordinate decomposition applies. The expansion by subsets of coordinates is the product-space decomposition underlying the Hoeffding decomposition \cite{Hoeffding}.

For each $Q_l$ take its decomposition by centered coordinates, namely
$Q_l=\sum_{S\subseteq[l]} B_{l,S}$, where $B_{l,S}$ depends only on the
coordinates in $S$ and has integral zero in each such coordinate
separately. This is obtained by expanding the product of the commuting
operators $E_i+(I-E_i)$, where $E_i$ averages coordinate $i$.
Dihedral symmetries permute the summands. The empty-coordinate term is
$q_l$; the one-coordinate terms are $r_l-q_l$.

Expand the block contraction of a cactus using this decomposition. A
chosen term has a factor node for each bridge or chosen tensor summand,
and a variable node for each vertex belonging to at least one active
argument. Connect each factor to its arguments. This incidence graph is
a forest, since the original cactus has a forest of vertex--block
incidences and we have only removed incidences. An arity-zero factor is
an isolated node. A variable of degree one makes the term zero by
centering, which for the bridge follows from balancedness. This leaves
interaction trees in which every variable has degree at least two. Give
a bridge factor weight one and a cycle factor its original cycle length.
Weights add to the number of selected edges. Each nontrivial tree has
at least two leaf factors, each a one-coordinate cycle term. Further,
each collection of complete factors connected in this tree gives a
connected subgraph of the original cactus when we restore all vertices
of its cycles; the weight is its edge count.

\subsection*{A cumulant lift without a degree bound}
Let the finite type model have centered orthonormal basis
$u_1,\ldots,u_m$ for the mean-zero type functions. Expand every
odd-cycle tensor by centered coordinate sets as above, and expand each resulting
factor of positive arity in tensor products of these basis functions.
Give a cycle factor its cycle length as weight, and a bridge weight one.
For each selected cactus and each selection of centered factor summands,
the factor--variable incidence graph is a forest.

We use the usual partition formula for joint cumulants \cite{Speed}. At a variable with $j$ incident factors replace the expectation of the
$j$ basis functions there by its moment--cumulant expansion
\[
 \mathbb E\prod_{a=1}^j X_a
 =\sum_{\pi}\prod_{B\in\pi}\kappa(X_a:a\in B),
\]
where $\pi$ runs over the set partitions of $[j]$ and $\kappa$ denotes
the joint cumulant. All functions are centered, so singleton blocks
vanish. Replace the variable vertex by one vertex for each partition
block, carrying the corresponding joint cumulant. The resulting graph
is again a forest: splitting a vertex distributes its incident edges
among new vertices and cannot create a cycle. Each variable now has
degree at least two. A scalar cycle factor is an isolated tree. For
each choice of partitions, sum over the basis indices on all incidences.
This contraction factors over the resulting trees. Give each tree the
sum of its factor weights.

\begin{lemma}\label{lem:cumulant-lift}
For any integer $M\ge2$ there are finite type data whose contribution
from each of these partition choices is its original contribution
multiplied by $M^{2e+o}$, where $e$ and $o$ count the trees of even
and odd weight, respectively. The $g$-cycle trace doubles.
\end{lemma}
\begin{proof}
Put $N_s=(M^2+sM)/2$ for $s=\pm1$. On a new finite probability space
take independent copies $X_{s,a}$ of the old type, for
$1\le a\le N_s$, and set
\[
 Y_{s,i}=N_s^{-1/2}\sum_{a=1}^{N_s}u_i(X_{s,a}).
\]
These features are centered and orthonormal over the pairs $(s,i)$.
Their joint cumulant at $j$ ports vanishes if both signs occur.
When every sign is $s$, it is $N_s^{1-j/2}$ times the original joint
cumulant of the corresponding $u_i$. This follows by multilinearity
and vanishing of mixed cumulants of independent groups. Both
identities follow in turn by differentiating the logarithm of the
joint moment-generating function at the origin; the finite support
ensures its existence there.

Lift a factor of arity $d$ and weight $w$ in its basis expansion by
replacing each basis function by $Y_{s,i}$, multiplying by
$s^w N_s^{1-d/2}$ and summing over $s$. For $d=0$ the same rule just
multiplies the scalar by $\sum_s s^w N_s$. The construction respects
the dihedral symmetries when lifted centered parts are added back
to each cycle tensor. Since the bridge has $d=2,w=1$, its lifted
operator acts as $A$ on the span of the positive-sign features, as
$-A$ on the negative-sign span and as zero on their orthogonal
complement. In particular it is balanced and its $g$-th trace is
$2\operatorname{Tr}(A^g)$.

Each factor chooses one sign, and each variable cumulant enforces a
common sign on its incident factors. The signs therefore agree within
each tree and are chosen independently across trees, even when the
trees arose by splitting the same old variable. On a fixed-sign tree
of weight $w$ the factors and variable cumulants together supply
$s^wN_s$, since $\sum_v(1-\deg(v)/2)=1$ for every tree. Summing over
signs multiplies an even tree by $M^2$ and an odd tree by $M$.
The multiplier is independent of every basis index, so the identity
holds for the whole contraction associated with the partition choices.
\end{proof}

\subsection*{The girth bound}
\begin{theorem}\label{thm:forest-range}
If $g\le 4h+6$, the $g$-deck of $H$ is of Class I or II. In particular,
principal counts decide weak local commonness for all graphs of shortest
even cycle length at most $18$.
\end{theorem}
\begin{proof}
Suppose that a nonzero balanced kernel has all even coefficients through
order $g$ equal to zero, and that the deck is not of Class II. Use the
odd-cycle tensor realization and compression lemmas to pass to finite
types with a balanced symmetric bridge kernel $A$ and dihedrally
invariant odd-cycle tensors $Q_l$. In this model a cactus density is its
block contraction, with $A$ on every bridge and $Q_l$ on every $l$-cycle.
Compression preserves those contractions and can only decrease the
$g$-cycle density. A strict decrease would give Class II, since a
negative finite-model list can be realized with an arbitrarily small
positive error in its $g$-cycle term and no other error. Thus the new list
is flat and $D=\operatorname{Tr}(A^g)>0$. Here and below a finite-model
negative list gives Class II by this same realization. Row and tensor
integrals refer to the weighted type space. Write $r_l$ for the
one-coordinate marginal of $Q_l$ and $q_l=\int r_l$.

If $h=\infty$ or $g\le2h$, the $C_g$ term is strictly positive and the
only possible even cactus terms through $g$ are, at equality, the
nonnegative squares $q_h^2$ and $\int r_h^2$. Thus $g>2h$.
The coefficient at order $2h$ is a nonnegative linear combination of
these two squares, with coefficients counting disjoint and one-vertex
intersecting pairs. In particular a one-vertex intersection of two
$h$-cycles forces $r_h=0$.

Assume for a moment that $r_h\ne0$. In fact an $h$-cycle cannot meet an
$l$-cycle in exactly one vertex for any $h+l\le g$. If it can, take the
least such $l>h$. On two equally weighted types take a unit mean-zero
function $f$, set $A=0$, and prescribe $Q_h(x_1,\ldots,x_h)=\sum_i f(x_i)$,
$Q_l(x_1,\ldots,x_l)=-\sum_i f(x_i)$, all remaining tensors zero.
Bare cycles and any graph with a bridge vanish. Every nontrivial
leafless component that survives must have at least two terminal cycle
blocks, each of length $h$ or $l$. If a term of weight at most $h+l$
uses an $l$-cycle, it can contribute at even order only as a touching
mixed pair at $h+l$, giving $-\int f^2$. Otherwise a terminal $h$-cycle
would have to touch another $h$-cycle, which is excluded. The even
cycle has zero finite-model trace. This gives a negative list.
The proof also shows directly why cycles longer than $g-h$ are irrelevant
to the exclusion.

We first dispose of two cases in which the shortest length can be
ignored as a terminal cycle. If $q_h\ne0$, no two disjoint $h$-cycles
can occur, and no two touching $h$-cycles can occur. In particular each
cactus through order $g$ has at most one $h$-cycle. Every coefficient in
the finite test is therefore affine in $Q_h$. At a flat point the
whole list stays zero if $Q_h$ is replaced by zero: otherwise varying
$Q_h$ along the line through its original and zero value gives a negative
first changed entry on one side of that point. In the resulting model
every term containing an $h$-block vanishes. If $r_h=0$, each terminal
$h$-cycle and each bare $h$-cycle has zero density when integrated into
the rest of the graph.

In either case, mark the length $h$ inactive, giving all longer
lengths the designation active. A surviving component is a bare active
cycle or has at least two active cycles, since a nontrivial connected
leafless cactus has at least two leaf blocks. At most three active cycles
fit in $g<4(h+2)$. There are either two or three active cycles in any
surviving non-cycle even term. In the former case the number of connected
components with odd total number of bridges and inactive cycles is zero,
and in the latter it is one. Indeed at most one component can contain
any bridges or inactive cycles, and parity gives the claim. For
completeness, take spins $s=\pm1$ with probabilities
$p_s=(1+s/M)/2$, $M>\sqrt 2$. On the same-spin block multiply $A$ by
$s/p_s$ and put zero across blocks. Multiply $Q_l$ by
$\mathbf1_{s_1=\cdots=s_l=s}p_s^{1-l}$ times $M$ for active lengths
or $s$ for inactive lengths, summing over $s$. For a connected cactus, $|V|=1+\sum_B(|V(B)|-1)$, where $B$ ranges over its blocks. Its spin factor is therefore $M^k\sum_s p_s s^b$, where $k$
counts active cycles and $b$ counts bridges and inactive cycles.
Multiplying over components shows that every surviving even cactus is
multiplied by $M^2$. The $g$-cycle trace is $2D$ since the bridge
operator is a direct sum of $A$ and $-A$, up to zero eigenvalues.
The order-$g$ coefficient becomes $s_H(C_g)(2-M^2)D<0$, as desired.

It remains to consider $q_h=0$, $r_h\ne0$. In this case the touching
exclusion holds. If $Ar_h\ne0$, $H$ cannot contain two $h$-cycles
joined by a two-edge path internally disjoint from them. Indeed at order
$2h+2$ only this pair could contribute: a disjoint mixed pair contains
the factor $q_h=0$, a touching mixed pair is excluded, and three cycles
would require at least $3h$ edges. The pair contributes $\|Ar_h\|_2^2$.
If $2h+2=g$ the strictly positive $C_g$ term only strengthens the
contradiction. We now treat $Ar_h=0$ and $Ar_h\ne0$ together.

In this case, the bounds
$O=h+2$ for an odd tree and $E=2h+4$ for an even tree apply directly
to each nonzero cumulant-tree contraction. Indeed a nontrivial tree
has at least two leaves, both unary cycle factors. Restoring its
factors gives a connected edge subgraph of the original cactus.
A path in the split incidence forest projects to a simple path in the
old incidence forest, since repeated vertices would give a closed
trail with distinct edges. An odd weight smaller than $O$ could only
come from $q_h=0$. The even possibilities below $E$ are the touching
$h,h$ or $h,h+2$ pairs and the $h,h$ pair with a two-edge connector.
The touching cases have been excluded. The connector has been excluded
when $Ar_h\ne0$. When $Ar_h=0$, all its variable cumulants have arity
two and are covariance pairings, i.e. ordinary inner products of the
centered functions. Its entire tree contraction is therefore
$\langle r_h,A^2r_h\rangle=0$. This reasoning applies equally when a
variable of this tree arose from a split of higher degree. It requires
no termwise vanishing before summation over basis indices.

Since $g<2E$ and $E=2O$, a contributing cumulant forest of even
weight at most $g$ consists of either one even tree or two odd trees.
The lemma therefore multiplies every surviving term by $M^2$, while
the even-cycle trace doubles. A flat finite model consequently yields
a negative coefficient at $g$ for $M\ge2$, with all previous even
coefficients zero.
\end{proof}

\section{Odd cycles of different lengths with no short even connector}

Write $B(\ell,d,m)$ for two odd cycles of lengths $\ell,m$ joined
by a path of length $d$ which is internally disjoint from both.
When $d=0$ the cycles have just one vertex in common. Write $r_\ell$
for the rooted cycle density, $q_\ell=\int r_\ell$, and $T$ for
the kernel operator. Thus the density of $B(\ell,d,m)$ is
$\langle r_\ell,T^d r_m\rangle$.

\begin{theorem}\label{thm:unlike}
Let $H$ have shortest even cycle length $g<\infty$. Suppose that
every $B(\ell,d,m)\subseteq H$ with $d$ even and $\ell\ne m$ has
at least $g$ edges. Then the $g$-deck is of Class I or II. In particular,
Problem~1 has an affirmative answer for these graphs, with no restriction
on the number of odd cycle lengths or on $g$.
\end{theorem}
\begin{proof}
Suppose the deck has no Class II direction, and fix a nonzero balanced
kernel $U$ with all even coefficients through order $g$ zero. We will
derive a contradiction. Call a length \emph{scalar} if
$r_\ell=q_\ell$ almost everywhere. A nonscalar length can be marked
\emph{dead} once we know both that $T r_\ell=0$ and that $H$ contains
no $B(\ell,0,\ell)$ of size less than $g$. The remaining nonscalar lengths
are called live. Initially mark no nonscalar lengths dead.
Let $K$ be the smaller of $g$ and the least size of an even-connector
barbell in $H$ with two live endpoint lengths, taking the latter
size as infinity if no such barbell exists.

We describe the connected leafless odd cacti that can contribute
through order $K$. At the endpoint $K=g$, temporarily set aside a cactus
that is itself a mixed even-connector barbell of size exactly $g$.
In every other cactus considered, two touching cycles have the same
length. Indeed, a touching pair of different lengths has at least
$g$ edges and would be the whole cactus. Group the cycle blocks into
maximal unions linked by vertex contacts and call each such union an
island. An island has a single cycle length. Contracting each island
to one vertex leaves a tree whose edges are the original bridges.
Two distinct cycles whose islands have the same colour in the
bipartition of this tree are joined by an even connector. To see
this, follow the unique route between the cycles in the block tree.
It uses an even number of bridges. Whenever the route enters and
leaves an intermediate cycle at different vertices, choose its
even-length arc between those vertices. If the route goes through
a single attachment vertex, no edge inside that cycle is needed.
This also works when the two cycles belong to the same island.
When there is a third cycle, the resulting barbell is proper, since
its path uses at most one arc of a third cycle.

In a component containing a bridge every leaf of the contracted
tree is an island, by leaflessness. In a leaf island of scalar length
$\ell$, successively integrating the cycle blocks towards the unique
bridge gives the constant $q_\ell^k$, where $k$ is the number of cycles
in the island. Integration across the bridge then gives zero by
balancedness. A leaf island of dead length has only one cycle,
because touching cycles of its length were excluded at marking
(the exceptional size-$g$ equal touching pair has no bridge).
Its integration across the bridge gives $T r_\ell=0$.
Thus a nonzero component with a bridge has at least two live cycles.
If there are three live cycles, two have islands of the same colour.
If there are only two live cycles and their islands have opposite
colours, any third cycle is nonlive and has the colour of one of them.
This gives a mixed even-connector barbell properly contained in the
component, contrary to the hypothesis. It follows that every such
component with at least three cycles has a proper even-connector
barbell between live cycles. In a component having no bridge all
cycles form one island. A scalar island gives $q_\ell^k$. A dead
island is a bare cycle, apart from a possible equal touching pair
at size $g$. In a live island with at least three cycles any touching
pair is a proper live even-connector barbell.

Consequently every even coefficient below $K$ is a polynomial in the
means $q_\ell$ and the densities of odd-connector barbells of total size
less than $K$ with live endpoints. Here bare cycles, including those
of dead lengths, always contribute their means. At order $K<g$ the
only additional terms are stand-alone even-connector barbells of size
$K$ with equal live endpoint lengths. At $K=g$ also allow $C_g$, and
include every even-connector barbell of size $g$ as a separate term
if necessary, irrespective of the endpoint types. These descriptions
hold for every kernel satisfying the designated scalar and dead
conditions; any further zero evaluations simply contribute zero.

Apply Lemma~\ref{lem:realization}.
In the notation needed here it allows any symmetric balanced bridge
operator $A$ on a finite type space, and arbitrary prescribed rooted
odd profiles $r'_\ell$ on that space. Indeed, use the symmetric
conditional array
\[
 Q_\ell(i_1,\dots,i_\ell)=
 q_\ell+\sum_{a=1}^\ell (r'_\ell(i_a)-q_\ell),
 \qquad q_\ell=\mathbb E r'_\ell .
\]
The realized kernel has those profiles constant on each type; on
functions of the type its operator acts as $A$. Its $g$-cycle density lies in $[\operatorname{Tr}(A^g),\operatorname{Tr}(A^g)+\delta)$ for any prescribed $\delta>0$. A finite space of sufficiently large cardinality
provides as many orthonormal mean-zero type functions as needed.

We first match the odd-connector data. For each odd total order $L<K$
needed, define a symmetric matrix $M_L$ on the live lengths by setting
its $(\ell,m)$ entry to $\langle r_\ell,T^{L-\ell-m}r_m\rangle$
when the positive odd connector is needed, and to zero elsewhere.
Choose distinct positive $a_i$, one for every odd index from $1$ to
the largest such $L=L_0$, filling unused matrices with zero.
For $s>0$, solve
\[
 \sum_i (s a_i)^L D_i=M_L\qquad (L=1,3,\ldots,L_0).
\]
The matrices $D_i$ are symmetric and $O(s^{-L_0})$ entrywise, by
inverting the Vandermonde matrix in $a_i^2$ after removing row and
column factors. Decompose $D_i$ as the difference of two positive
semidefinite matrices and each of the latter as a sum of outer
products $vv^{\mathsf T}$, using its spectral decomposition.
For each such vector take an orthonormal eigenfunction of $A$ at
$\lambda=+s a_i$ or $-s a_i$ according to the sign, and give $r'_\ell$
coefficient $\lambda^\ell v_\ell$ along it. Extend $v$ by zero outside
the live lengths and give every profile the constant part $q_\ell$.
A barbell of total size $L=\ell+d+m$ receives
$\lambda^L v_\ell v_m$ from that eigenfunction. Hence these features
match all the desired odd moments exactly; at even total order $K$
their contribution to each barbell is $O(s^{K-L_0})$. If there are
no odd moments to match, omit these features. Their number is bounded
independently of $s$, so $\operatorname{Tr}(A^g)=O(s^g)$.

For $K<g$ the only new terms, after subtracting the mean contribution
$q_\ell^2$ of a touching equal pair, are positive multiples of
$\|r_\ell-q_\ell\|_2^2$ for $d=0$ or
$\|T^{d/2}r_\ell\|_2^2$ for even $d>0$. The just-constructed
model keeps every earlier coefficient zero and makes all these
additional terms tend to zero. If their original sum was positive,
we obtain a strict negative at $K$, since the original coefficient
is zero. Otherwise every such term vanishes. A live length in a
touching pair must then already have been scalar, a contradiction.
Each length participating through $d>0$ satisfies $T r_\ell=0$ by
self-adjointness. It cannot have a touching pair in $H$, since that
pair would have had size $2\ell<K$ with the same live length. Mark
these lengths dead. At least one live length is eliminated; finitely
many repetitions therefore reach $K=g$.

At $K=g$ we preserve the original even barbell values to within
$o(1)$ while making the even cycle density tend to zero. Restore the
Gram matrix of the centered projections of the $r_\ell$ onto
$\ker T$ on a fresh mean-zero nullspace of $A$. This affects only
the touching pairs and respects every designated scalar or dead
condition. For the original nonzero eigenmodes $(\rho,f)$ define
$w_\ell=\rho^{-\ell}\langle r_\ell,f\rangle$. Take a finite set of
these modes and form $G=\sum |\rho|^g ww^{\mathsf T}$ on all odd
lengths below $g$. Write $G/2=\sum vv^{\mathsf T}$, and for each
$v$ add a pair of orthonormal eigenfunctions of $A$ of eigenvalues
$\lambda=+s,-s$, giving $r'_\ell$ coefficients $\lambda^\ell v_\ell$.
The pair cancels at all odd orders. At total order $g$ the new
features give exactly the contributions of the selected original
modes to every even barbell. The vectors $w$ vanish on all
scalar and dead coordinates. A sufficiently large finite set
of modes approximates every relevant original even barbell
contribution to any chosen accuracy, since the spectral series
$\sum_\rho \rho^d\langle r_\ell,f\rangle\langle r_m,f\rangle$
is absolutely convergent for $d\ge0$. Keep that finite set fixed
and then take $s$ small; the even trace still tends to zero.
All lower coefficients remain exactly zero. Make the aggregate
approximation error smaller than half of the original positive
contribution $s_H(C_g)\operatorname{Tr}(T^g)$. The resulting
order-$g$ coefficient is strictly negative, giving the contradiction.
\end{proof}

\subsection*{A necessary matrix condition at the first even connector}
Suppose no even-connector barbell of any pair of odd lengths has size less than $g$. The matrix of counts at $g$ has the following restriction.
Write $n_{lt}$ for the number of even-connector pairs at size $g$
with cycle lengths $l,t$ (counting unordered pairs). Let $C$ be
the symmetric matrix with diagonal $C_{ll}=n_{ll}$ and off-diagonal
$C_{lt}=n_{lt}/2$. In the absence of a Class II witness, $C$ is
positive semidefinite. Indeed, prescribe centered profiles
$r_l=u_l(f_++f_-)$ where $f_+,f_-$ are orthonormal eigenfunctions
with eigenvalues $1,-1$, using Lemma~\ref{lem:realization} on a finite type space with these two modes and with $Q_l$ having the specified one-coordinate marginals. This makes
every bare cycle and odd-path pair zero. Any leafless connected odd cactus with at least three cycles contains a proper even-connector pair, by the tree argument in the preceding proof. Thus through $g$ the only surviving even terms are $C_g$ and the even-connector pairs at $g$. Their total pair contribution is $2u^{\mathsf T}Cu$. We may take $t(C_g)<3$, because the two prescribed modes have trace $2$ at $g$ and the realization error can be less than $1$. A negative value of the quadratic form would give a witness after increasing all $u_l$ by a common factor.

\section{Cacti having at most two cycles per component}\label{sec:mixed-basic}
\begin{theorem}\label{thm:mixed-basic}
Let $H$ have finite even girth $g$. Suppose every connected subgraph of
$H$ with minimum degree at least two, at most $g$ edges and no even
cycle has at most two cycles. Then the $g$-deck is of Class I or II.
The odd cycle lengths and the lengths of the paths between cycles
are unrestricted.
\end{theorem}
\begin{proof}
Assume that the deck is not of Class II and admits a flat nonzero
direction. Use finite-model compression and odd-cycle tensor
realization. Compression must preserve the $g$-cycle trace $D>0$,
since a strict reduction gives Class II. Write $A$ for the balanced
bridge operator, $q_a$ for the mean of the $a$-cycle tensor,
and $R_a=r_a-q_a$ for its centered one-coordinate marginal.
All these data are on a finite weighted type space. On any refinement
we can prescribe arbitrary mean-zero vectors $R_a$ and means $q_a$
independently by taking
\[
 Q_a(x_1,\ldots,x_a)=q_a+\sum_{i=1}^a R_a(x_i).
\]
This yields the required block contractions, since a cycle in a
two-cycle component has at most one attachment.
A negative list in such a model gives Class II, even if the negative
entry is at $g$, by realizing with arbitrarily small error in the
$g$-cycle trace and exact cactus contractions.

The following enumeration has the form of a compatible-object expansion, as in monomer--dimer partition functions \cite{HL}. The weights here come from cycle and path densities and can have either sign. Call each actual odd cycle in $H$ of length $a<g$ a monomer and give
it weight $q_a$. Call each actual barbell consisting of cycles of lengths
$a,b$ with a connecting path of length $d\ge0$ a dimer, of weight
\[
 x_B=\langle R_a,A^dR_b\rangle.
\]
We only use objects of size at most $g$, with size the number of edges.
Length zero means the cycles meet at one vertex. For positive $d$ the
dimer weight is its full block contraction by balancedness. A touching
pair has full contraction $q_aq_b+x_B$, and is therefore counted in two
ways, as two monomers and as one dimer. Two distinct monomers with
total size at most $g$ are either disjoint or meet at one vertex.
Indeed, otherwise their union has a noncycle block and hence contains
a theta, whose even cycle is a proper subgraph of the union. Thus the
monomer product $q_aq_b$ is available for every such pair.

Two distinct dimers with total size at most $g$ must be vertex-disjoint.
Otherwise their union is connected, leafless and has at most $g$ edges.
An even cycle in it would be a proper edge subgraph and contradict the
even girth. If the union has at least three cycles it contradicts the
hypothesis. In the only remaining case the union is itself a cactus
with just two cycles. Its connecting path (or touching vertex) is
unique, so it contains just one dimer. By the same reasoning, a
monomer of size $a$ and a dimer of size at most $a$ whose sizes sum to
at most $g$ are vertex-disjoint: the monomer is too long to be one of
the two constituent cycles. In particular, for two distinct objects
of equal size $l$ with $2l\le g$, the product of their weights is
counted once by the expansion, including the two-monomer case.

We first show that all the means may be set to zero at a flat point.
If only one $a$-cycle occurs in $H$ or $2a>g$, the truncated list is
affine in $q_a$ with all $R_b,A$ held fixed. If any slope were nonzero,
the first such even coefficient could be made negative, all preceding
ones being zero. Set these means to zero successively, preserving
flatness and the trace. If some nonzero $q_a$ remains, there are
$n\ge2$ cycles of its length and $2a\le g$. Let $l$ be the smallest
size of any object with nonzero weight, so $l\le a$. Write $S_l$ for
the sum of weights of the size-$l$ objects.

Suppose $l<a$. If $l$ is even, flatness gives $S_l=0$. If $l$ is odd,
vary $q_a$. There is no change in any even coefficient before $a+l$.
At that order the slope is $nS_l$, since a varying monomer can be
paired with any size-$l$ object, by the preceding intersection
observations. Thus $S_l=0$ also in this case. We may multiply all
object weights by any $c>0$ by multiplying the means by $c$ and all
centered profiles by $\sqrt c$. Below $2l$ all even coefficients are
linear in the object weights, and remain zero. At $2l$ the coefficient
of $c^2$ is
\[
 \frac12\left(S_l^2-\sum_{i:\,|i|=l}w_i^2\right)<0,
\]
where $w_i$ are the individual object weights. This gives Class II
for large $c$.

Consequently $l=a$. Replace $q_a$ by $cv$ and multiply all other
object weights by $c$ (in particular all dimers by $c$). The smaller
even coefficients still vanish, since below $2a$ they are linear and
the size-$a$ monomer is odd. Let $z_i$ be the weights of the
size-$a$ dimers and $S=\sum_i z_i$. The coefficient of $c^2$ at
$2a$ is
\[
 \binom n2v^2+nSv+\tfrac12(S^2-\sum_i z_i^2).
\]
If some $z_i\ne0$, take $v=-S/(n-1)$ to make it strictly negative.
If every $z_i=0$, the original quadratic contribution at $2a$ was
$\binom n2q_a^2>0$. Thus by flatness the linear contribution was
strictly negative, even after accounting for a possible positive
$g$-cycle term. Set $v=0$ and let $c$ be large. Both alternatives
contradict the assumption on the deck. This proves the assertion
about the means.

Now all monomers vanish. The total dimer contribution is the product
$\prod_B(1+x_Bt^{|B|})$ through degree $g$, since any collection of
distinct dimers with total size at most $g$ is vertex-disjoint. Write
this product as $E(t)O(t)$, separating its even-size dimer factors in
$E$ and odd-size dimer factors in $O$. Set $S_j=\sum_{|B|=j}x_B$ for
even $j$, and $P_j=[t^j]O(t)$ for even $j>0$. Let $b$ be the least
size of an even dimer with nonzero value, or infinity if none exists.
Through even orders $j<2b$ we have $[t^j]E(t)=S_j$.

Here is a common moment transformation on all dimers. Choose a
finite positive measure $\nu=\sum_i w_i\delta_{\tau_i}$ on the real
line and write $m_j=\sum_i w_i\tau_i^j$. In a real orthonormal
mean-zero eigenbasis for $A$ (including its centered nullspace), take
one copy of every eigenvector for each $i$. Change its eigenvalue
$\lambda$ to $\tau_i\lambda$ and change the corresponding coordinate
of $R_a$ to $\sqrt{w_i}\tau_i^a$ times its original coordinate.
These are valid mean-zero eigenvectors and rooted profiles on a
sufficiently large finite type space. The transformation gives
\[
 x_B' = m_{|B|} x_B,\qquad
 \operatorname{Tr}((A')^g)=D\sum_i\tau_i^g.
\]
The same calculation applies to $d=0$ and to null eigenvectors, using
$A^0=I$. In particular every individually zero dimer remains zero.

If some $S_j$ or $P_j$ is nonzero at even $j<2b$, $j\le g$, take the
first such $j=K$. The smaller even coefficients of $E$ and $O$
vanish separately. At $K$, flatness says that $S_K+P_K=0$ if $K<g$,
and that $S_K+P_K<0$ if $K=g$. At least one of the two summands is
strictly negative. If $S_K<0$, use $\nu$ with equal masses $c/2$ at
$\pm1$. This kills the odd dimers and multiplies all even dimers by
$c$, and below $2b$ there are no products of nonzero even dimers.
At $K$ choose $c$ large enough to dominate even the possible
$g$-cycle trace $2D$ with its multiplicity.

If $P_K<0$, choose positive $\nu$ with $m_j=1$ at odd
$1\le j<K$, with $m_K\to0$ and all support points tending to zero.
Explicitly, choose $K/2$ distinct positive $u_i$ and solve
$\sum_i c_i(s)(su_i)^j=1$ for these odd $j$. Invertibility follows
from the Vandermonde matrix on $u_i^2$, giving
$c_i(s)=O(s^{-(K-1)})$ as $s\downarrow0$. Place mass $|c_i(s)|$ at
$\operatorname{sign}(c_i(s))su_i$, omitting zero coefficients.
Then $m_K=O(s)$. All relevant odd dimer values are fixed, all lower
$S_j$ are still zero, and at $K$ the even-dimer linear contribution and
the possible $g$-cycle trace tend to zero. This gives Class II.

If the preceding alternatives never apply and $g<2b$, flatness at
$g$ contradicts $D>0$. It remains that $2b\le g$ and every $S_j,P_j$
below $2b$ is zero. In particular $S_b=0$. Use equal masses $c/2$ at
$\pm1$ again. The smaller even coefficients vanish, whereas at order
$2b$ the dimer contribution is
\[
 c S_{2b}-\frac{c^2}{2}\sum_{|B|=b}x_B^2 .
\]
This is strictly negative for sufficiently large $c$ even with the
possible cycle contribution added. We have obtained Class II in every
case.
\end{proof}

\section{A spectral obstruction at every even girth}
\label{sec:flat-spectrum}
The witness in Section~\ref{sec:equality} has rank four and two distinct absolute eigenvalues. The following obstruction explains some of this spectral complexity. Let $T$ be the integral operator of a bounded symmetric kernel $U$.
Write $r_s$ for its rooted $s$-cycle density and $q_s=\int r_s=\operatorname{Tr}(T^s)$.
Call $U$ flat if $a_j(U)=0$ for all even $2\le j\le g$.

\begin{theorem}\label{thm:flat-spectrum}
Suppose that $H$ has finite shortest even cycle length $g$ and its
$g$-deck is not of Class II. Every nonzero flat kernel has both positive
and negative eigenvalues, rank at least three, and nonzero eigenvalues
of at least two distinct absolute values.
\end{theorem}

\begin{proof}
A flat kernel is balanced. Call two odd cycles compatible if they are
disjoint or meet in exactly one vertex. Let $w$ be the smallest sum of
lengths of a compatible pair in $H$, with $w=\infty$ if none exists.
Every even-sized leafless odd cactus contains such a pair. Thus for
$w>g$ the only possible contribution at order $g$ is a strictly
positive multiple of $t(C_g,U)$. For $w\le g$, the only possible
odd-cactus terms at order $w$ consist of the two cycles of a minimum
pair, without any further edges.

If one minimum pair has distinct lengths $s<t$, the deck is of
Class II. Indeed one can prescribe constant rooted odd-cycle profiles
$+1$ at $s$, $-1$ at $t$ and zero at the other odd lengths below $g$,
in a balanced kernel with $t(C_g)$ arbitrarily small. To see this, use
\cite[Lemma~8]{HKKV} to prescribe those odd power sums and an
arbitrarily small $g$-th power sum. Take the resulting numbers as
eigenvalues on distinct nonconstant Walsh characters, whose squares
are identically one. There is no earlier even principal term. At $w$
only mixed pairs of lengths $s,t$ have nonzero odd-cactus density,
each equal to $-1$. This proves the claim even if $w=g$.

It follows that $w=2s$ and all minimum pairs have lengths $s,s$. Their
densities are $q_s^2$ and $\|r_s\|_2^2$. Flatness rules out $w=g$
because of the additional positive even-cycle term. At $w<g$ it
forces $q_s=0$, since at least one of these squares occurs. Thus $T$
has eigenvalues of both signs. In rank two their $s$-th powers sum
to zero, so they have the same absolute value.

It remains to exclude a common nonzero spectral radius $\lambda$,
meaning that every nonzero eigenvalue belongs to
$\{-\lambda,\lambda\}$. For every odd $l\ge3$ the spectral expansion
gives $r_l=\lambda^{l-3}r_3$, and hence $q_l=0$ by $q_s=0$. Put
$r=r_3$. If $r=0$, a terminal cycle in each odd cactus makes its
density zero, leaving the strictly positive even-cycle term at $g$.
Assume $r\ne0$.

A pair of touching cycles has density a positive multiple of
$\|r\|_2^2$. For two disjoint cycles joined by a path of length $d\ge1$,
the density is a positive multiple of $\langle r,T^d r\rangle$.
If $d$ is even, this is positive whenever $T r\ne0$.
If $d$ is odd, $T^d=\lambda^{d-1}T$, so all these odd-path pairs
have the same sign, with zero allowed.

Choose the smallest even $j\le g$ at which some leafless subgraph
has nonzero density; $C_g$ ensures that such $j$ exists. Consider
any nonzero term of order $j$ other than $C_g$. If it contains a
touching pair, minimality forces it to consist of that pair, which
has positive density. Otherwise its cycles are vertex-disjoint and
it has no bare cycle component, as $q_l=0$. Contracting the cycles
of a nontrivial component gives a tree whose leaves are contracted
cycles. If $T r=0$, integrating a leaf cycle and its unique incident
bridge kills the term. We may therefore assume $T r\ne0$.

Every connected component with three or more vertex-disjoint cycles
contains as a proper edge subgraph a pair joined by an even path.
Indeed, take three marked vertices in the contracted tree. Some two
have the same bipartite colour, so their tree path has even length.
At an intermediate cycle on that path, either the two attachments
coincide or one of the two arcs between them has even length.
Choosing the even arc at each such cycle gives an even connector
in the original cactus. An edge of the third cycle is omitted.
The resulting even-path pair has positive density, violating minimality
of $j$. Hence all components of the term are two-cycle pairs.
An even-path pair must again be the entire term and is positive.
Otherwise each component has odd size, so there are an even number
of components. Their common sign gives a positive product.
Thus every nonzero term at order $j$ is positive, contradicting
flatness.
\end{proof}

\section{Checks, remaining questions and provenance}
The sharp universal threshold for the basic test is $14$. For the principal test the least even girth of a counterexample lies between $20$ and $46$ inclusive. The lower bound follows from Theorem~\ref{thm:forest-range} with $h\ge3$. The example giving the upper bound uses $a=3$ in Theorem~\ref{thm:main}. Deciding which of the intermediate even girths admit a counterexample would already sharpen the distinction between the two deck problems. The rank-four witness and Theorem~\ref{thm:flat-spectrum} also leave a concrete spectral question: can rank three occur for a nonzero flat direction of a deck outside Class~II?

The recognition theorem gives a terminating procedure for every finite input, including graphs with no even cycle. It leaves open a structural description of all weakly locally common graphs of the kind sought by Csóka, Hubai and Lovász. Hatami and Norine proved undecidability for general linear inequalities between homomorphism densities \cite{HN}. Here the coefficient lists come from edge subsets of a single input graph, in a fixed order. Both this structure and the strict trace inequality in Section~\ref{sec:recognise} enter the decision proof.

\paragraph{Reproducible checks.}
The archive includes a standard-library Python exhaustive check at $g=14$. It enumerates edge subsets in each small component, discards degree-one selections, tests exact component isomorphisms, and combines the resulting multisets through order $14$. The only discrepancy is the single three-arm graph in Figure~\ref{fig:basic}. A separate integer-polynomial verifier enumerates cycle and path selections for the principal construction. It checks its first operator square after the two odd means vanish, all cancellations through $g+2$ on its zero locus, and the final switch. The polynomial identities were checked at all even $g$ from $46$ through $200$ for $a=3$, and at four even girths each for $a=5,7,9,11,13$. A third check verifies the spectral filter and the two cubic-moment equations with exact rational arithmetic, using scaled moments to remove $\sqrt c$. It checks all $378$ admissible pairs with $a\in\{3,5,7,9,11,13\}$ and $g\le200$. The explicit edge totals in the text refer to the examples before their optional $2$-connected completion. The analytic realization, rank reduction and range theorems are argued in the text; these finite computations check the constructions.

\paragraph{Origin and review status.}
Jonathan Noel posed the research prompts that led to this project. The proposed mathematical arguments, exposition, diagrams and verification scripts were produced with OpenAI ChatGPT/Codex. The material is offered for others to verify, develop and prepare for publication. In particular, checking the preservation of the tree contractions in Section~\ref{sec:recognise} and the absence of extra even coefficients in the five-cycle construction gives independent ways to audit the two main arguments.


\begin{thebibliography}{99}
\bibitem{BPR} S. Basu, R. Pollack and M.-F. Roy, \emph{Algorithms in Real Algebraic Geometry}, 2nd ed., Springer, 2006. \href{https://doi.org/10.1007/3-540-33099-2}{Publisher}.
\bibitem{BT} C. Bayer and J. Teichmann, The proof of Tchakaloff's theorem, \emph{Proc. Amer. Math. Soc.} \textbf{134} (2006), 3035--3040. \href{https://arxiv.org/abs/math/0502473}{Preprint}.
\bibitem{CGLM} P. Comon, G. Golub, L.-H. Lim and B. Mourrain, Symmetric tensors and symmetric tensor rank, \emph{SIAM J. Matrix Anal. Appl.} \textbf{30} (2008), 1254--1279. \href{https://arxiv.org/abs/0802.1681}{Preprint}.
\bibitem{CHL} E. Csóka, T. Hubai and L. Lovász, Locally common graphs, \emph{J. Graph Theory} \textbf{102} (2023), 472--483. \href{https://doi.org/10.1002/jgt.22881}{Journal}.
\bibitem{FR} F. Franek and V. Rödl, Ramsey problem on multiplicities of complete subgraphs in nearly quasirandom graphs, \emph{Graphs Combin.} \textbf{8} (1992), 299--308. \href{https://www.cas.mcmaster.ca/~franek/journals/erdos_quasirandom.pdf}{Author's copy}.
\bibitem{FLS} M. Freedman, L. Lovász and A. Schrijver, Reflection positivity, rank connectivity, and homomorphism of graphs, \emph{J. Amer. Math. Soc.} \textbf{20} (2007), 37--51. \href{https://arxiv.org/abs/math/0404468}{Preprint}.
\bibitem{Goodman} A. W. Goodman, On sets of acquaintances and strangers at any party, \emph{Amer. Math. Monthly} \textbf{66} (1959), 778--783. \href{https://doi.org/10.1080/00029890.1959.11989408}{Journal}.
\bibitem{HKKV} R. Hancock, D. Král’, M. Krnc and J. Volec, Toward characterizing locally common graphs, \emph{Random Structures Algorithms} \textbf{62} (2023), 181--218. \href{https://doi.org/10.1002/rsa.21099}{Journal}; \href{https://arxiv.org/abs/2011.02562}{preprint}.
\bibitem{Hatami} H. Hatami, Graph norms and Sidorenko's conjecture, \emph{Israel J. Math.} \textbf{175} (2010), 125--150. \href{https://doi.org/10.1007/s11856-010-0005-1}{Journal}.
\bibitem{HN} H. Hatami and S. Norine, Undecidability of linear inequalities in graph homomorphism densities, \emph{J. Amer. Math. Soc.} \textbf{24} (2011), 547--565. \href{https://arxiv.org/abs/1005.2382}{Preprint}.
\bibitem{HL} O. J. Heilmann and E. H. Lieb, Theory of monomer-dimer systems, \emph{Comm. Math. Phys.} \textbf{25} (1972), 190--232. \href{https://doi.org/10.1007/BF01877590}{Journal}.
\bibitem{Hoeffding} W. Hoeffding, A class of statistics with asymptotically normal distribution, \emph{Ann. Math. Statist.} \textbf{19} (1948), 293--325. \href{https://doi.org/10.1214/aoms/1177730196}{Journal}.
\bibitem{JST} C. Jagger, P. Šťovíček and A. Thomason, Multiplicities of subgraphs, \emph{Combinatorica} \textbf{16} (1996), 123--141. \href{https://doi.org/10.1007/BF01300130}{Journal}.
\bibitem{KFL} F. R. Kschischang, B. J. Frey and H.-A. Loeliger, Factor graphs and the sum-product algorithm, \emph{IEEE Trans. Inform. Theory} \textbf{47} (2001), 498--519. \href{https://doi.org/10.1109/18.910572}{Journal}.
\bibitem{KNNVW} D. Král’, J. A. Noel, S. Norin, J. Volec and F. Wei, Non-bipartite $k$-common graphs, \emph{Combinatorica} \textbf{42} (2022), 87--114. \href{https://doi.org/10.1007/s00493-020-4499-9}{Journal}.
\bibitem{LNG} L. Lovász, \emph{Large Networks and Graph Limits}, Amer. Math. Soc. Colloq. Publ., vol. 60, 2012. \href{https://doi.org/10.1090/coll/060}{Publisher}.
\bibitem{LS} L. Lovász, Subgraph densities in signed graphons and the local Simonovits--Sidorenko conjecture, \emph{Electron. J. Combin.} \textbf{18} (2011), P127. \href{https://doi.org/10.37236/614}{Journal}.
\bibitem{P51} Proofs and People, \emph{Two questions of Csóka, Hubai and Lovász on locally common graphs}, project P000051, 2026, research draft. \href{https://proofsandpeople.org/#P000051}{Project record}.
\bibitem{P52} Proofs and People, \emph{Common and uncommon graphs with identical local subgraph counts}, project P000052, 2026, research draft. \href{https://proofsandpeople.org/#P000052}{Project record}.
\bibitem{Serre} J.-P. Serre, \emph{Linear Representations of Finite Groups}, Springer, 1977. \href{https://doi.org/10.1007/978-1-4684-9458-7}{Publisher}.
\bibitem{Speed} T. P. Speed, Cumulants and partition lattices, \emph{Austral. J. Statist.} \textbf{25} (1983), 378--388. \href{https://doi.org/10.1111/j.1467-842X.1983.tb00391.x}{Journal}.
\bibitem{Thomason} A. Thomason, A disproof of a conjecture of Erdős in Ramsey theory, \emph{J. London Math. Soc.} \textbf{39} (1989), 246--255. \href{https://doi.org/10.1112/jlms/s2-39.2.246}{Journal}.
\end{thebibliography}
\end{document}